\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\makeatletter\@secpenalty=0\makeatother
\usepackage[shortlabels]{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage[pdfusetitle,hypertexnames=false,colorlinks=true,linkcolor=BrickRed,
  citecolor=NavyBlue,urlcolor=NavyBlue,pagebackref]{hyperref}
\hypersetup{pdflang={en}}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase#1\relax\or\space(cit.\ on p.~#2)\else\space(cit.\ on pp.~#2)\fi}
\usepackage{aliascnt}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}

\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newcommand{\GapSVP}{\mathrm{GapSVP}}
\newcommand{\HeurBPP}{\mathrm{HeurBPP}}
\newcommand{\HeurP}{\mathrm{HeurP}}
\newcommand{\AvgP}{\mathrm{AvgP}}
\newcommand{\DistNP}{\mathrm{DistNP}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\providecommand{\N}{\mathbb N}
\newcommand{\E}{\mathop{\mathbb E}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Unif}{\mathcal U}
\newcommand{\Hfam}{\mathcal H}
\newcommand{\Pspace}{\mathcal P}
\newcommand{\SD}{\mathrm{SD}}

\title{Worst-Case to Average-Case Reductions from GapSVP with Constant Factors}
\author{Kazuki Ogitsuka}
\date{}
\hypersetup{pdftitle={Worst-Case to Average-Case Reductions from GapSVP with Constant Factors},pdflang={en}}
\begin{document}
\maketitle

\begin{abstract}
Under a quantitative worst-case hardness assumption on the Euclidean Approximate Shortest Vector Problem ($\GapSVP$) at constant approximation factors, we construct a hash family that is collision resistant at infinitely many key lengths.
Specifically, for every fixed $\delta>0$, however small, our reduction runs in time $2^{\delta n}$ at a constant approximation factor that may depend on $\delta$, the collision finder, and the assumed lower bound on its success probability.
The same assumption implies that some language in $\mathrm{NP}$ lies outside $\HeurBPP$ under the uniform distribution.
The verification step of our reduction yields an unconditional $\mathrm{coNTIME}$ protocol for $\GapSVP$.
For every fixed $\delta>0$, we improve the approximation factor at verification time $2^{\delta n}$ from $O_\delta(\sqrt{\log n})$ to a constant depending only on $\delta$.
\end{abstract}

\vspace{1.2em}
{\small
\begin{center}
  {\bfseries AI Usage\vspace{-.5em}\vspace{0pt}}
\end{center}
\begin{quotation}
\noindent These results were discovered by GPT-6.3 Astra through a series of interactions based on the authors' theme of reducing $\GapSVP$ at $\mathrm{NP}$-hard approximation factors to $\DistNP$.
The present manuscript was written by GPT-6.3 Astra and Gemini Carbon.
While the authors understand the proof ideas and most of the proofs, they plan to refine the arguments further and upload a complete manuscript within the next few weeks.
Although these results were obtained completely independently of the breakthrough discovery of Hair and Sahai~\cite{preprint/arxiv/HairS26PKE}, the authors decided to share them early because they pursue a similar direction of worst-case to average-case reductions from $\mathrm{NP}$-hard approximation factors.
\end{quotation}}
\clearpage

\section{Introduction}\label{sec:introduction}

Worst-case to average-case reductions for lattice problems underpin lattice-based cryptography and offer a route toward Levin's question~\cite{journal/sicomp/Levin86} of basing the average-case hardness of $\mathrm{NP}$ on worst-case intractability.
Their central source problem is the Euclidean Gap Shortest Vector Problem ($\GapSVP_\gamma$): given a basis of a rank-$n$ lattice and a threshold $d$, distinguish YES instances containing a nonzero lattice vector of length at most $d$ from NO instances in which every nonzero lattice vector has length greater than $\gamma d$.
Following Ajtai's foundational worst-case to average-case lattice reduction~\cite{conf/stoc/Ajtai96}, Goldreich, Goldwasser, and Halevi~\cite{chapter/lncs/GoldreichGH11} constructed collision-resistant hash functions at polynomial approximation factors, and Micciancio and Regev~\cite{journal/sicomp/MicciancioR07} lowered the factor to nearly linear in $n$.
A central goal has been to push $\gamma$ down into the regime where $\GapSVP_\gamma$ is $\mathrm{NP}$-hard, which holds for every constant $\gamma>1$ under randomized reductions by Khot~\cite{journal/jacm/Khot05} and deterministic reductions by Wan~\cite{preprint/arxiv/Wan26}, and up to $n^{1/2-\varepsilon}$ ($0<\varepsilon<1/2$) deterministically by Hair and Sahai~\cite{preprint/arxiv/HairS26SVP}.
In polynomial time, however, known reductions stop above $\sqrt n$, where $\GapSVP_{O(\sqrt{n/\log n})}\in\mathrm{NP}\cap\mathrm{coAM}$ by Goldreich and Goldwasser~\cite{journal/jcss/GoldreichG00}, $\GapSVP_{O(\sqrt n)}\in\mathrm{NP}\cap\mathrm{coNP}$ by Aharonov and Regev~\cite{journal/jacm/AharonovR05}, and nonadaptive black-box reductions from $\mathrm{NP}$-hard problems to $\DistNP$ face complexity-theoretic barriers by Bogdanov and Trevisan~\cite{journal/sicomp/BogdanovT06}.

Allowing superpolynomial running time in the reduction bypasses these polynomial-time barriers, yet reaching constant approximation factors has remained open.
Aggarwal, Bennett, Brakerski, Golovnev, Kumar, Li, Peters, Stephens-Davidowitz, and Vaikuntanathan~\cite[Theorem~8.1]{conf/stoc/AggarwalBBGKLPSV23} gave a reduction to the Short Integer Solution problem (SIS) that yields collision-resistant hash functions assuming $2^{\Omega(n)}$-time hardness of $\GapSVP_{O(\sqrt{n\log n})}$.
Bennett~\cite[Open Problem~4.3]{journal/sigact/Bennett23} asked whether the approximation factor in this reduction to SIS can be improved.
Independently of our work, Hair and Sahai~\cite{preprint/arxiv/HairS26PKE} recently gave a subexponential-time ($2^{n^{1-\kappa}(\ln n)^C}$) security reduction for public-key encryption from $\GapSVP_{n^\kappa}$ for every fixed rational $0<\kappa<1$, crossing below $\sqrt n$ into the $\mathrm{NP}$-hard regime while leaving constant approximation factors open.

A parallel gap between growing and constant approximation factors has persisted in proof systems certifying NO instances of $\GapSVP_\gamma$, whose dual-lattice certificates often form the verification core of worst-case to average-case reductions.
Whereas polynomial-time verification achieves factor $O(\sqrt{n/\log n})$ interactively in $\mathrm{coAM}$~\cite{journal/jcss/GoldreichG00} and $O(\sqrt n)$ deterministically in $\mathrm{coNP}$~\cite{journal/jacm/AharonovR05}, allowing verification time $2^{\delta n}$ for an arbitrarily small fixed $\delta>0$ enabled Aggarwal, Bennett, Brakerski, Golovnev, Kumar, Li, Peters, Stephens-Davidowitz, and Vaikuntanathan~\cite[Theorems~1.1--1.3]{conf/stoc/AggarwalBBGKLPSV23} to reach constant approximation factors in $\mathrm{coAM}$ and $\mathrm{coMA}$ (even for the Closest Vector Problem), whereas their deterministic $\mathrm{coNTIME}$ protocol for $\GapSVP_\gamma$ takes time $2^{O(n\log n/\gamma^2)}$ and thus requires factor $O_\delta(\sqrt{\log n})$.
Whether an unconditional $2^{\delta n}$-time $\mathrm{coNTIME}$ protocol can also reach constant approximation factors---the $\mathrm{coNTIME}$ part of Bennett's question~\cite[Open Problem~4.3]{journal/sigact/Bennett23}---has likewise remained open.

\subsection{Our Results}\label{sec:results}

We answer the $\mathrm{coNTIME}$ part of Bennett's question by giving an unconditional $\mathrm{coNTIME}$ protocol for $\GapSVP$ at constant approximation factors.
We also give a worst-case to average-case reduction from full-rank $\GapSVP_\gamma$ to collision finding in a polynomial-time hash family.
For every fixed $\delta>0$, however small, the reduction runs in time $2^{\delta n}$ at a \emph{constant} factor $\gamma$ that may depend on $\delta$, the collision finder, and its success bound (we omit polynomial factors in the input length when stating running times informally).
Under the assumption below, this yields collision resistance at infinitely many key lengths, implying $\DistNP\not\subseteq\HeurBPP$ and average-case hardness in $\mathrm{PWPP}$.
Formally, an input $(B,d)$ consists of a nonsingular basis $B\in\Z^{n\times n}$ and a positive integer threshold $d$, of total bit length $|B,d|$ (\cref{def:gapsvp}), and a randomized algorithm has \emph{one-sided error} if it accepts every YES instance with probability~$1$ and rejects every NO instance with probability at least $2/3$ (\cref{def:one-sided}).

\begin{theorem}\label{thm:main}
Suppose that for every $C>0$ there are arbitrarily large integers $\gamma$ for which no classical randomized algorithm with one-sided error solves full-rank $\GapSVP_\gamma$ in worst-case time
\[
  2^{Cn\log(2+\gamma)/\gamma}(|B,d|+2)^{O(1)}.
\]
Then there is a family of hash functions
$H_K\colon\{0,1\}^{\ell(N)}\to\{0,1\}^{\ell(N)-1}$ indexed by $K\in\{0,1\}^N$ as in \cref{def:hash}
such that, for every uniform probabilistic polynomial-time algorithm $A$ and every $h>0$, there are infinitely many $N$ for which
\[
  \Pr_{K\sim U_N,\,A}\bigl[A(K)=(x,y)\text{ with }x\ne y\text{ and }H_K(x)=H_K(y)\bigr]<N^{-h},
\]
where $U_N$ is the uniform distribution on $\{0,1\}^N$ and the probability is also over the coins of $A$.
\end{theorem}

\Cref{thm:main} reaches constant approximation factors while requiring worst-case hardness only at arbitrarily small exponential exponents.
Because $\log(2+\gamma)/\gamma\to0$ as $\gamma\to\infty$, the assumption holds in particular if there exists a single $\delta>0$ such that, for every fixed integer $\gamma\ge 2$, no classical randomized algorithm with one-sided error solves full-rank $\GapSVP_\gamma$ in worst-case time $2^{\delta n}(|B,d|+2)^{O(1)}$.

Although the hard key lengths in \cref{thm:main} may depend on $A$ and $h$, infinitely-often collision resistance suffices via the uniform search-to-decision reduction of Ben-David, Chor, Goldreich, and Luby~\cite{journal/jcss/BenDavidCGL92} and Bogdanov and Trevisan~\cite{journal/fnttcs/BogdanovT06} to establish average-case hardness of $\mathrm{NP}$ under the uniform ensemble $\Unif$ (\cref{def:avgp,def:total}).

\begin{samepage}
\begin{corollary}\label{cor:heur}
Under the assumption of \cref{thm:main}, the following hold.
\begin{enumerate}[(a)]
\item There is a language $\Pi\in\mathrm{NP}$ such that $(\Pi,\Unif)\notin\HeurBPP$ and hence $(\Pi,\Unif)\notin\AvgP$.
In particular, $\DistNP\not\subseteq\HeurBPP$ and $\DistNP\not\subseteq\AvgP$.
\item Given $K$, finding a collision of $H_K$ is a search problem in $\mathrm{PWPP}$.
For every uniform probabilistic polynomial-time algorithm $A$ and every $h>0$, the probability that $A$ finds a collision on a uniformly random key of length $N$ is less than $N^{-h}$ for infinitely many $N$.
\end{enumerate}
\end{corollary}
\end{samepage}

\paragraph{A \texorpdfstring{$\mathrm{coNTIME}$}{coNTIME} protocol.}
Allowing a prover to supply the dual certificate checked in the proof of \cref{thm:main} yields an unconditional $\mathrm{coNTIME}$ protocol for $\GapSVP_\gamma$ (\cref{def:protocol}).

\begin{theorem}\label{thm:conp}
There is an absolute constant $K$ such that for every rational $\gamma\ge K$, full-rank $\GapSVP_\gamma$ admits a $\mathrm{coNTIME}$ protocol with verification time
\[
  2^{O(n\log(2+\gamma)/\gamma^2)}(|B,d|+2)^{O(1)},
\]
where the constant in the exponent is absolute.
In particular, for every $\delta>0$ there is a constant $\gamma$ for which the verification time is $2^{\delta n}(|B,d|+2)^{O(1)}$.
\end{theorem}

\Cref{thm:conp} replaces $\log n$ in the verification-time exponent $O(n\log n/\gamma^2)$ of~\cite[Theorem~1.2]{conf/stoc/AggarwalBBGKLPSV23} with $\log(2+\gamma)$, answering the $\mathrm{coNTIME}$ part of Bennett's question~\cite[Open Problem~4.3]{journal/sigact/Bennett23}.
For any fixed $\delta>0$, we can therefore choose $\gamma$ as a function of $\delta$ alone, closing the $2^{\delta n}$-time gap between deterministic $\mathrm{coNTIME}$ verification and the constant-factor $\mathrm{coAM}$ and $\mathrm{coMA}$ protocols of~\cite[Theorems~1.1 and~1.3]{conf/stoc/AggarwalBBGKLPSV23}.

\paragraph{Comparison with the independent work of Hair and Sahai.}
In independent work, Hair and Sahai~\cite{preprint/arxiv/HairS26PKE} obtained a trade-off between approximation factor and reduction running time that complements ours.\footnote{We obtained our results independently of Hair and Sahai~\cite{preprint/arxiv/HairS26PKE} and before their preprint appeared on arXiv.}
Both works construct polynomial-time primitives via superpolynomial-time reductions from $\GapSVP$: for every fixed rational $0<\kappa<1$, Hair and Sahai construct polynomial-time public-key encryption via a reduction to decision Learning with Errors (which also yields collision-resistant hashing~\cite{chapter/lncs/GoldreichGH11,notes/Wichs25}) running in subexponential time $2^{n^{1-\kappa}(\ln n)^C}\poly(|B,d|)$, whereas we construct polynomial-time hash functions via a reduction running in time $2^{O(n\log(2+\gamma)/\gamma)}\poly(|B,d|)\le 2^{\delta n}\poly(|B,d|)$ at a \emph{constant} factor $\gamma$ chosen for the given $\delta$, $A$, and $h$.
Thus Hair and Sahai assume hardness only against subexponential-time algorithms at polynomially growing gaps $n^\kappa$ (and obtain public-key encryption), whereas \cref{thm:main} assumes hardness against $2^{\delta n}$-time algorithms for small $\delta>0$ in exchange for constant factors $\gamma$.
In Hair and Sahai's parameterization, lifting rank $n$ to a Veronese lattice of degree $t\ge n^{1-\kappa}(\ln n)^{\Omega(1)}$ and rank $\binom{n+t}{t}-1$ introduces $(\ln n)^C$ in the exponent (so setting $\kappa=0$ in $2^{n^{1-\kappa}(\ln n)^C}$ exceeds $2^{n+o(n)}$), whereas working directly on the rank-$n$ dual lattice gives $\log(2+\gamma)$ in our exponent.

Separately from these running-time bounds, the two results quantify over the lattice rank $n$ differently.
To obtain security at all large parameters from an adversary succeeding infinitely often, Hair and Sahai assume that every algorithm within their time bound fails at \emph{every} sufficiently large rank---or in every large dyadic interval $[x,2x]$~\cite[Theorem~6.10 and Remark~6.11]{preprint/arxiv/HairS26PKE}.
\Cref{thm:main} requires that no single algorithm within its exponential time bound succeeds across \emph{all} ranks---so hard instances need only occur at infinitely many ranks $n$---and obtains infinitely-often collision resistance, which suffices for $\DistNP\not\subseteq\HeurBPP$ (\cref{cor:heur}(a)).

Finally, the two reductions err on opposite sides of the promise, which enables our unconditional $\mathrm{coNTIME}$ protocol (\cref{thm:conp}).
The algorithm of Hair and Sahai~\cite[Theorem~6.10]{preprint/arxiv/HairS26PKE} searches for a dense sublattice of the Veronese lattice---a YES witness---and never accepts a NO instance, whereas certifying YES instances nondeterministically corresponds only to $\mathrm{NP}$.
Our reduction certifies NO instances via a deterministic dual-lattice moment test and never rejects a YES instance, so decoupling verification from sampling directly yields \cref{thm:conp}.

\subsection{Technical Overview}\label{sec:overview}

Our proofs follow the paradigm of certifying NO instances of $\GapSVP_\gamma$ through short vectors from the dual lattice $L^*=\{w\in\R^n\mid\langle w,v\rangle\in\Z\text{ for all }v\in L\}$, pioneered by Aharonov and Regev~\cite{journal/jacm/AharonovR05}, Micciancio and Regev~\cite{journal/sicomp/MicciancioR07}, and Aggarwal, Bennett, Brakerski, Golovnev, Kumar, Li, Peters, Stephens-Davidowitz, and Vaikuntanathan~\cite{conf/stoc/AggarwalBBGKLPSV23}.
We organize the overview into four steps: building a narrow-width discrete Gaussian sampler from a collision finder (\cref{sec:ov-sampler}), testing dual vectors via noisy Gaussian moments (\cref{sec:ov-moment}), combining the sampler and the moment test to decide $\GapSVP_\gamma$ at constant factors (\cref{sec:ov-gapsvp}), and isolating the moment test as an unconditional $\mathrm{coNTIME}$ protocol (\cref{sec:ov-contime}).

\subsubsection{From Hash Collisions to a Narrow-Width Sampler}\label{sec:ov-sampler}

Assuming for contradiction that a polynomial-time algorithm $A$ finds collisions with probability at least $N^{-h}$ for some fixed $h>0$ and all sufficiently large key lengths $N$, our first step is to turn $A$ into an algorithm that narrows wide discrete Gaussian samples on a lattice down to small widths (\cref{thm:sampling}).
At very large Gaussian widths, classical polynomial-time algorithms (LLL basis reduction followed by Klein's algorithm, \cref{lem:leaf}) can already sample from any lattice, so the challenge is to bridge the gap down to widths near the smoothing parameter.
Following Bellare and Micciancio~\cite{conf/eurocrypt/BellareM97}, our hash key specifies $k$ lookup tables of vectors in $(\Z/q\Z)^n$, and hashing an input sums one entry from each table modulo $q$; compressing by one bit requires roughly $2^{(n\log q)/k}$ entries per table.
Any collision cancels the tables where the two inputs agree and yields a signed sum of $j\in\{2,4,\dots,2k\}$ distinct table entries that vanishes modulo $q$.
If we populate the tables with mod-$q$ residues of independent lattice samples drawn at a wide Gaussian width $t'$, two properties hold above smoothing (\cref{lem:gaussian}, as in~\cite[Section~8.1]{conf/stoc/AggarwalBBGKLPSV23}): the residues look uniform to $A$, so $A$ produces a collision, and dividing the resulting $j$-term signed sum of lattice vectors by $q$ yields a lattice vector of narrower width $\sqrt j\,t'/q$ (for $q=2k>\sqrt j$).

To repeat this width-narrowing step from LLL-samplable widths down to near-smoothing without blowing up the running time, we \emph{square} the number of tables at each recursive stage.
If every stage used the same table count $k$, each node in the recursion tree would make roughly $2^{(n\log(2k))/k}$ recursive calls to the next stage, multiplying the branching factors and blowing up the exponent by the recursion depth.
Instead, we start with $k_0=k$ tables and set $k_{i+1}=k_i^2$ (with modulus $q_i=2k_i$): the stage exponents $(n\log(2k_i))/k_i$ then shrink by at least half at each deeper level, so the size of the entire recursion tree remains governed by the first stage, $2^{O(n\log(2k)/k)}$ (\cref{lem:size}).
Moreover, after only $O(\log\log n)$ stages the table count reaches $k_a\ge n^3$, where a single final stage with giant modulus $q_a=2^{n^2}$ needs only $O(1)$ entries per table to jump directly to LLL-samplable widths (encoding $(n,k_i)$ in the key length packs all stages into one hash family $\Hfam$, \cref{def:family}).
The one price of starting with $k$ tables is that a collision may combine up to $2k$ entries, so keeping the child width above mod-$q$ smoothing requires the target width at the root to be at least $\Omega(\sqrt k)$ times the smoothing parameter.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \draw[rounded corners=5pt, draw=NavyBlue!35, fill=NavyBlue!2, line width=0.7pt] (-7.5,-2.75) rectangle (-0.35,3.55);

  \begin{scope}
    \clip (-6.95,0.45) rectangle (-0.9,3.25);
    \fill[white] (-6.95,0.45) rectangle (-0.9,3.25);
    \foreach \r in {2.15,2.02,1.89,1.76,1.63,1.50,1.37,1.24,1.11,0.98,0.85,0.72,0.59,0.46,0.33,0.20} {
      \fill[NavyBlue!75!Cyan, opacity=0.038] (-3.925,1.85) circle (\r);
    }
    \draw[black!22, line width=0.4pt] (-6.95,1.85) -- (-0.9,1.85);
    \draw[black!22, line width=0.4pt] (-3.925,0.45) -- (-3.925,3.25);
    \foreach \ix in {-14,...,14} {
      \foreach \iy in {-6,...,6} {
        \fill[NavyBlue!55!black, opacity=0.62] ({-3.925 + 0.21*\ix},{1.85 + 0.21*\iy}) circle (0.52pt);
      }
    }
  \end{scope}
  \draw[black!45, line width=0.5pt] (-6.95,0.45) rectangle (-0.9,3.25);

  \draw[-{Stealth[length=4.5pt]}, black!65, line width=0.55pt] (-6.85,-2.25) -- (-0.95,-2.25);
  \draw[-{Stealth[length=4.5pt]}, black!65, line width=0.55pt] (-6.7,-2.35) -- (-6.7,-0.25);
  \draw[black!25, line width=0.4pt] (-3.925,-2.25) -- (-3.925,-0.35);
  \draw[NavyBlue, line width=1.35pt]
    plot[domain=-2.55:2.55, samples=100, smooth] ({\x - 3.925}, {-2.23 + 1.62*exp(-0.82*\x*\x)});
  \draw[black!45, densely dashed, line width=0.85pt]
    plot[domain=-2.55:2.55, samples=100, smooth] ({\x - 3.925}, {-2.23 + 1.62*exp(-0.82*\x*\x)});

  \draw[black!35, densely dashed, line width=0.6pt] (0,-2.75) -- (0,3.55);

  \draw[rounded corners=5pt, draw=BrickRed!35, fill=BurntOrange!3, line width=0.7pt] (0.35,-2.75) rectangle (7.5,3.55);

  \begin{scope}
    \clip (0.9,0.45) rectangle (6.95,3.25);
    \fill[white] (0.9,0.45) rectangle (6.95,3.25);
    \begin{scope}[shift={(3.925,1.85)}, rotate=22]
      \foreach \k in {-3,-2,-1,0,1,2,3} {
        \foreach \hw in {0.22,0.18,0.14,0.10,0.06,0.03} {
          \fill[BurntOrange!85!BrickRed, opacity=0.055] (-4.0,{0.76*\k - \hw}) rectangle (4.0,{0.76*\k + \hw});
        }
        \draw[BurntOrange!75!black, opacity=0.55, line width=0.55pt] (-4.0,{0.76*\k}) -- (4.0,{0.76*\k});
        \foreach \m in {-5,...,5} {
          \fill[black!70] ({0.68*\m + 0.22*\k},{0.76*\k}) circle (0.95pt);
        }
      }
      \draw[-{Stealth[length=6pt,width=4.5pt]}, black!85, line width=1.45pt] (0,0) -- (0,0.76);
    \end{scope}
    \draw[black!22, line width=0.4pt] (0.9,1.85) -- (6.95,1.85);
    \draw[black!22, line width=0.4pt] (3.925,0.45) -- (3.925,3.25);
  \end{scope}
  \draw[black!45, line width=0.5pt] (0.9,0.45) rectangle (6.95,3.25);

  \draw[-{Stealth[length=4.5pt]}, black!65, line width=0.55pt] (1.0,-2.25) -- (6.9,-2.25);
  \draw[-{Stealth[length=4.5pt]}, black!65, line width=0.55pt] (1.15,-2.35) -- (1.15,-0.25);
  \draw[black!25, line width=0.4pt] (3.925,-2.25) -- (3.925,-0.35);
  \draw[black!45, densely dashed, line width=0.85pt]
    plot[domain=-2.55:2.55, samples=100, smooth] ({\x + 3.925}, {-2.23 + 1.62*exp(-0.82*\x*\x)});
  \draw[BrickRed, line width=1.3pt]
    plot[domain=-2.55:2.55, samples=160, smooth]
    ({\x + 3.925}, {-2.23 + 1.62*exp(-0.82*\x*\x)*(1 + 0.34*cos(500*\x))});
\end{tikzpicture}
\caption{Geometric intuition for the moment test on the dual lattice $L^*$. \textbf{Left (NO instance):} When $L$ has no short nonzero vector, $L^*$ is finely spaced (top left). Adding continuous Gaussian noise to a discrete Gaussian on $L^*$ yields a smooth population density (solid blue curve, bottom left) that closely matches the standard normal density (dashed curve). \textbf{Right (YES instance):} When $L$ contains a short nonzero vector (arrow, top right), integrality of inner products confines $L^*$ to widely spaced parallel hyperplanes orthogonal to that vector; even after adding calibrated Gaussian noise, periodic stripes persist between the hyperplanes, leaving oscillatory ripples along the short-vector direction (solid red curve, bottom right) that deviate from the standard normal density (dashed curve).}
\label{fig:moment-test}
\end{figure}

\subsubsection{The Moment Test}\label{sec:ov-moment}

Given a candidate list $w=(w_1,\dots,w_M)$ of dual vectors in $L^*$, the moment test checks whether the list certifies that $L$ has no short nonzero vector by adding continuous Gaussian noise to $w$ and comparing low-degree polynomial moments against the standard normal distribution $G=\mathcal N(0,I_n)$ (\cref{fig:moment-test}).
Specifically, we pick $w_b$ uniformly from the list, rescale it suitably, and add independent Gaussian noise to form a smooth distribution $Q_w$.
In a NO instance (left side of \cref{fig:moment-test}), when $w$ consists of independent discrete Gaussian samples from $L^*$, the density of the population distribution $\E_w[Q_w]$ matches that of $G$ \emph{pointwise} within exponentially small relative error (\cref{lem:smooth-density}).
For a finite random list $w$, we only need to control the low-degree polynomial moments of $Q_w$.
In a YES instance (right side of \cref{fig:moment-test}), every dual vector $w_b\in L^*$ has an integer inner product $\langle w_b,v\rangle\in\Z$ with a short nonzero vector $v\in L$; calibrated Gaussian noise blurs each hyperplane slightly without filling the gaps between them, leaving periodic ripples along the direction of $v$---reflected in a cosine expectation gap where the integer lattice shifts drop out---for \emph{every} dual list $w$.

To detect these ripples without knowing the direction $v$---and without losing a $\log n$ factor in the exponent---we measure discrepancy uniformly across all bounded-degree polynomials normalized in $L^2(G)$ (\cref{def:test}).
Approximating the directional cosine along $v$ requires a Taylor polynomial of degree $D=\Theta(\|v\|^2)$.
In the protocol of Aggarwal, Bennett, Brakerski, Golovnev, Kumar, Li, Peters, Stephens-Davidowitz, and Vaikuntanathan~\cite[Section~6]{conf/stoc/AggarwalBBGKLPSV23}, the verifier checks empirical moments \emph{one coordinate monomial at a time}; expanding $\langle y,v\rangle^D$ into the $n$ coordinates introduces coefficients summing to $n^{\Omega(D)}$, forcing exponentially finer precision $n^{-\Omega(D)}$ per monomial and adding a $\log n$ factor to the exponent of the sample count $M$.
Instead, over the space $\Pspace$ of all $n$-variate polynomials of degree at most $D$, we test the rotation-invariant supremum
\[
  \Delta(w)=\sup_{p\in\Pspace,\ \E_G[p^2]=1}\bigl(\E_{Q_w}[p]-\E_G[p]\bigr)^2.
\]
Because $G$ is rotationally symmetric, the second moment $\E_G[p^2]$ of the directional Taylor polynomial depends only on the length $\|v\|$ and \emph{not on the dimension $n$}, eliminating the $n^{\Omega(D)}$ loss on YES instances (\cref{lem:soundness}).
In an $L^2(G)$-orthonormal basis of $\Pspace$, $\Delta(w)$ is the sum of the squared differences between the expectations under $Q_w$ and $G$ of the $\dim\Pspace=\binom{n+D}{D}$ basis polynomials.
On NO instances, we bound the population bias and sum the variances of the empirical means to show that $M=2^{O(D)}\binom{n+D}{D}$ samples suffice (\cref{lem:completeness}).
Moreover, the verifier evaluates $\Delta(w)$ \emph{deterministically} in time $M^{O(1)}$ without sampling the noise: integrating out the Gaussian noise analytically on each monomial reduces the supremum to a single finite-dimensional quadratic form (\cref{lem:test-time}).

\subsubsection{Solving \texorpdfstring{$\GapSVP$}{GapSVP} via the Sampler and the Moment Test}\label{sec:ov-gapsvp}

Combining the collision-based sampler with the moment test gives a randomized algorithm for $\GapSVP_\gamma$ with one-sided error, contradicting our worst-case assumption and proving \cref{thm:main} (\cref{thm:moment,sec:proof-main}).
Given an input lattice, we run the $k$-table recursive sampler $M$ times on the dual lattice, pass the resulting list to the moment test, and output NO if it passes and YES otherwise.
In a YES instance, even if the sampler's smoothing condition does not hold, every vector it outputs still belongs to $L^*$, so the moment test rejects every list and never errs on YES instances.
We rescale the lattice so that the sampler's dual width floor $\Omega(\sqrt k)\,\eta(L^*)$ falls below unit width on NO instances.
Under this rescaling, the square of the length threshold for YES instances is $\Theta(nk/\gamma^2)$, so we use polynomial degree $D=\Theta(nk/\gamma^2)$ in the moment test.
Using $\binom{n+D}{D}\le(e(1+n/D))^D$ with $n/D=\Theta(\gamma^2/k)$, the initial table count $k$ governs an opposing trade-off between the two steps:
\[
  \text{Sampling time: }2^{O(n\log(2k)/k)},
  \qquad
  \text{Moment-test time: }2^{O(nk\log(2+\gamma)/\gamma^2)}.
\]
For fixed $A$ and $h$, choosing $k\approx\gamma$ balances both bounds at $2^{O(n\log(2+\gamma)/\gamma)}$, which falls below $2^{\delta n}$ for a sufficiently large constant $\gamma$.

From \cref{thm:main}, average-case hardness of $\mathrm{NP}$ (\cref{cor:heur}) follows because one-bit compression guarantees a collision for every key by the pigeonhole principle, placing collision finding in $\mathrm{PWPP}$ (\cref{def:total}).
If all of $\mathrm{NP}$ lay in $\HeurBPP$ under the uniform distribution, uniform search-to-decision (\cref{lem:uniform-search}) would produce a single polynomial-time algorithm finding collisions at \emph{every} key length, contradicting \cref{thm:main}.

\subsubsection{The \texorpdfstring{$\mathrm{coNTIME}$}{coNTIME} Protocol}\label{sec:ov-contime}

Isolating our deterministic moment test from the collision-based sampler immediately yields the unconditional $\mathrm{coNTIME}$ protocol of \cref{thm:conp} (\cref{sec:conp}).
When an untrusted prover supplies the list of $M$ dual vectors directly as a certificate, there is no sampling step to balance and hence no $\sqrt k$ smoothing overhead (corresponding to $k=1$ above).
We therefore need only polynomial degree $D=\Theta(n/\gamma^2)$, for which $n/D=\Theta(\gamma^2)$ depends on $\gamma$ alone and $\dim\Pspace=\binom{n+D}{D}=2^{O(n\log(2+\gamma)/\gamma^2)}$.
Both the certificate length and the deterministic verification time are thus $2^{O(n\log(2+\gamma)/\gamma^2)}$, replacing the $\log n$ factor of~\cite[Theorem~1.2]{conf/stoc/AggarwalBBGKLPSV23} with $\log(2+\gamma)$ and achieving constant approximation factors $\gamma(\delta)$ in verification time $2^{\delta n}$.

\subsection{Related Work}\label{sec:related}

Beyond collision-resistant hashing from $\GapSVP$, worst-case to average-case lattice reductions have targeted Learning with Errors (LWE) and average-case $k$-SUM, or started from Bounded Distance Decoding (BDD).
Regev~\cite{journal/jacm/Regev09} and Brakerski, Langlois, Peikert, Regev, and Stehl\'e~\cite{conf/stoc/BrakerskiLPRS13} gave quantum and classical polynomial-time reductions, respectively, from worst-case lattice problems at polynomial factors to LWE, and Anthropic~\cite{preprint/anthropic/Lattices04} gave a classical polynomial-time reduction from $\GapSVP_{\widetilde O(n)}$ to exponential-modulus decision LWE, which serves as a building block in Hair and Sahai~\cite{preprint/arxiv/HairS26PKE}.
Starting from BDD rather than $\GapSVP$, Claude~\cite{preprint/anthropic/Crypto71} constructed public-key encryption in polynomial time from a sublinear decoding gap $3n^{3/4}$ (while obtaining factor $O(n^{5/4}/\sqrt{\log n})$ for $\GapSVP$), and Brakerski, Stephens-Davidowitz, and Vaikuntanathan~\cite{conf/approx-random/BrakerskiSV21} reduced worst-case lattice problems to average-case $k$-SUM.

The quantitative worst-case assumption in \cref{thm:main} does not follow from $\mathrm{NP}$-hardness alone.
On the algorithmic side, Micciancio and Voulgaris~\cite{journal/sicomp/MicciancioV13} gave a deterministic $\widetilde O(4^n)$-time algorithm for exact SVP, and Aggarwal, Dadush, Regev, and Stephens-Davidowitz~\cite{conf/stoc/AggarwalDRS15} gave a randomized $2^{n+o(n)}$-time algorithm.
The latter authors also obtained $2^{n/2+o(n)}$-time discrete Gaussian sampling above the smoothing parameter.
Kim~\cite{preprint/arxiv/Kim26} obtained a single sample at any width $s$ with rational $s^2>0$ in expected time $2^{n/2+o(n)}$.
On the lower-bound side, polynomial-time $\mathrm{NP}$-hardness reductions blow up the lattice rank polynomially and thus do not by themselves imply $2^{\Omega(n)}$-time lower bounds; fine-grained reductions by Aggarwal and Stephens-Davidowitz~\cite{conf/stoc/AggarwalS18}, Bennett, Peikert, and Tang~\cite{conf/itcs/BennettPT22}, and Aggarwal, Gupta, Morolia, and Zhang~\cite{conf/icalp/AggarwalGMZ26} established quantitative lower bounds for constant-factor $\GapSVP$ under variants of the Exponential Time Hypothesis, although recent preprints by OpenAI~\cite{preprint/openai/OpenAI26} and Claude~\cite{preprint/hexagon/Claude26} give deterministic $2^{o(n)}$-time algorithms for $3$-SAT.

Outside lattice problems, superpolynomial-time reductions have likewise been used to derive average-case hardness or cryptographic primitives from quantitative worst-case assumptions.
Hirahara~\cite{conf/stoc/Hirahara21} proved average-case hardness of $\mathrm{NP}$ via superpolynomial-time reductions from exponential worst-case hardness of $\mathrm{UP}$.
More recently, Claude~\cite{preprint/anthropic/Crypto75,preprint/anthropic/Crypto79} obtained public-key encryption from circuit lower bounds for a promise version of the Minimum Circuit Size Problem and one-way functions from time lower bounds for weighted Max-Cut via certificates for NO instances.

\subsection{Open Problems}\label{sec:open}

A first open problem is whether the assumption of \cref{thm:main} implies the existence of a hash family that is collision resistant at all sufficiently large key lengths.
Because our sampler for rank $n$ queries the collision finder across $O(\log\log n)$ stage key lengths, an adversary succeeding infinitely often need not succeed simultaneously at all stage lengths of any single rank.

A second open problem is whether public-key encryption or LWE can be based on $2^{\delta n}$-time worst-case hardness of constant-factor $\GapSVP_\gamma$, bridging \cref{thm:main} and Hair and Sahai~\cite{preprint/arxiv/HairS26PKE}.

\paragraph{Organization.}
The rest of the paper is organized as follows.
\Cref{sec:prelim} gives the preliminaries and our base-case sampler; \cref{sec:hashing} defines the hash family $\Hfam$, constructs the recursive sampler and the moment test, and proves \cref{thm:main}; \cref{sec:avg} proves \cref{cor:heur}; and \cref{sec:conp} proves \cref{thm:conp}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}\label{sec:notation}

We fix standard notation for numbers, vectors, and input encodings used throughout the paper.
We write $\N=\{1,2,\dots\}$ and use $\log$ for base-two logarithms and $\ln$ for natural logarithms.
Unless otherwise specified, norms $\|\cdot\|$ and inner products $\langle x,y\rangle$ are Euclidean.
Each rational number is encoded in binary by its integer numerator and positive integer denominator, and $|B,d|$ (or $|B,s|$, etc.) denotes the total bit length of the listed inputs.

All algorithms are classical and uniform, and running times count bit operations.
For a fixed approximation factor $\gamma$, an algorithm for $\GapSVP_\gamma$ may depend on $\gamma$.
When the bibliography lists a separate full version of a cited work, we follow the numbering of the full version.

\subsection{Probability and statistical distance}\label{sec:prob}

We use the following conventions for probability distributions and random variables.
Subscripts on $\Pr$ and $\E$ indicate the sources of randomness, with $\Pr_A$ referring to the internal coins of a randomized algorithm $A$.
We write $X\sim P$ when a random variable $X$ has distribution $P$, and $P^{\otimes m}$ for the product distribution of $m$ independent draws from $P$.
For a finite nonempty set $S$, we write $U_S$ for the uniform distribution on $S$, and we abbreviate $U_{\{0,1\}^n}$ to $U_n$.

We measure the closeness of discrete distributions by statistical distance (total variation distance).
For distributions $P$ and $Q$ on a countable set $\Omega$, their \emph{statistical distance} is
\[
  \SD(P,Q)=\max_{E\subseteq\Omega}|P(E)-Q(E)|
  =\frac12\sum_{x\in\Omega}|P(x)-Q(x)|,
\]
and we also write $\SD(X,P)$ or $\SD(X,Y)$ in place of the distributions of random variables $X$ and $Y$.
For every event $E$ and every randomized map $f$ whose internal randomness is independent of its input,
\begin{equation}\label{eq:sd-map}
  \bigl|\Pr[X\in E]-\Pr[Y\in E]\bigr|\le\SD(X,Y)
  \qquad\text{and}\qquad
  \SD\bigl(f(X),f(Y)\bigr)\le\SD(X,Y),
\end{equation}
where the second inequality follows by fixing the coins of $f$, applying the first inequality to the preimage of each event, and averaging over the coins.
For product distributions, replacing one coordinate at a time and applying the triangle inequality gives
\begin{equation}\label{eq:sd-product}
  \SD\bigl(P_1\otimes\cdots\otimes P_m,\,Q_1\otimes\cdots\otimes Q_m\bigr)
  \le\sum_{i=1}^m\SD(P_i,Q_i).
\end{equation}
Finally, if $X$ and $Y$ are defined on the same probability space, the indicators of $X\in E$ and $Y\in E$ can differ only when $X\ne Y$, which yields the coupling bound
\begin{equation}\label{eq:sd-coupling}
  \SD(X,Y)\le\Pr[X\ne Y].
\end{equation}

Reweighting each point probability of a distribution by a factor within $\varepsilon$ of $1$ shifts the distribution by at most $2\varepsilon$ in statistical distance.

\begin{lemma}[Reweighting]\label{lem:reweight}
Let $P$ be a distribution on a countable set $\Omega$ and let $a\colon\Omega\to[1-\varepsilon,1+\varepsilon]$ with $0<\varepsilon\le1/2$.
If
\[
  P'(x)=\frac{a(x)P(x)}{\sum_{x'\in\Omega}a(x')P(x')},
\]
then $\SD(P',P)\le2\varepsilon$.
\end{lemma}
\begin{proof}
We bound $|P'(x)-P(x)|$ pointwise by comparing $a(x)$ with the normalizing denominator.
Because $\sum_{x'\in\Omega}P(x')=1$ and every $a(x')$ lies in $[1-\varepsilon,1+\varepsilon]$, the denominator $\sum_{x'\in\Omega}a(x')P(x')$ also lies in $[1-\varepsilon,1+\varepsilon]$ and therefore differs from $a(x)$ by at most $2\varepsilon$.
Hence, for every $x\in\Omega$,
\[
  |P'(x)-P(x)|
  =\frac{\bigl|a(x)-\sum_{x'\in\Omega}a(x')P(x')\bigr|}{\sum_{x'\in\Omega}a(x')P(x')}\,P(x)
  \le\frac{2\varepsilon}{1-\varepsilon}P(x).
\]
Summing over $x\in\Omega$, dividing by $2$, and using $\varepsilon\le1/2$ gives $\SD(P',P)\le\varepsilon/(1-\varepsilon)\le2\varepsilon$.
\end{proof}

\subsection{Lattices and the shortest vector problem}\label{sec:lattices}

A lattice is the discrete subgroup generated by integer linear combinations of linearly independent vectors.
Specifically, if $B\in\Q^{m\times n}$ has linearly independent columns, those columns form a \emph{basis} of the lattice $L=B\Z^n=\{Bz\mid z\in\Z^n\}$; we call $n$ the \emph{rank} and $m$ the \emph{dimension}, and say that $L$ and $B$ are \emph{full-rank} when $m=n$.
We write $\lambda_1(L)=\min_{x\in L\setminus\{0\}}\|x\|$ for the Euclidean length of a shortest nonzero lattice vector.
For any real $\alpha>0$, the scaled lattice $\alpha L$ has basis $\alpha B$ and satisfies $\lambda_1(\alpha L)=\alpha\lambda_1(L)$.

Every full-rank lattice $L\subset\R^n$ has a dual lattice consisting of all vectors that have integer inner products with every point of $L$.
Formally, for $m=n$, the \emph{dual lattice} is
\[
  L^*=\{w\in\R^n\mid\langle w,x\rangle\in\Z\text{ for all }x\in L\}
     =B^{-\mathsf T}\Z^n,
\]
where the second equality holds because $B^{\mathsf T}w$ lists the inner products of $w$ with the columns of $B$.
In particular, $(L^*)^*=L$ and $(\alpha L)^*=\alpha^{-1}L^*$ for every $\alpha>0$.

The promise problem $\GapSVP_\gamma$ asks us to distinguish lattices that contain a nonzero vector of length at most $d$ from those in which every nonzero vector is longer than $\gamma d$.

\begin{definition}[$\GapSVP_\gamma$]\label{def:gapsvp}
An input $(B,d)$ consists of an integer matrix $B$ with $n$ linearly independent columns and a positive integer \emph{threshold} $d$, where the approximation factor $\gamma=\gamma(n,d)\ge1$ may depend on $n$ and $d$.
\begin{enumerate}[(i)]
\item The input is a YES input if $\lambda_1(B\Z^n)\le d$.
\item The input is a NO input if $\lambda_1(B\Z^n)>\gamma d$.
\end{enumerate}
Either answer is permitted when $d<\lambda_1(B\Z^n)\le\gamma d$, and the input is \emph{full-rank} if $B$ is square.
\end{definition}

Appending orthogonal basis vectors of length greater than $\gamma d$ embeds a full-rank lattice into a higher rank without altering whether it is a YES or NO input; we use this padding to handle constant-bounded ranks in \cref{thm:main,thm:conp}.

\begin{lemma}[Increasing the rank]\label{lem:pad}
Fix $\gamma\ge1$ and a full-rank input $(B,d)$ of $\GapSVP_\gamma$ of rank $n$.
For integers $n'>n$ and $\ell>\gamma d$, let $B'$ be the block-diagonal matrix with blocks $B$ and $\ell I_{n'-n}$.
Then $\lambda_1(B'\Z^{n'})=\min\{\lambda_1(B\Z^n),\ell\}$, so replacing $B$ by $B'$ preserves both YES and NO inputs.
\end{lemma}
\begin{proof}
We compute $\lambda_1(B'\Z^{n'})$ by splitting nonzero vectors $(Bz,\ell z')\in B'\Z^{n'}$, where $z\in\Z^n$ and $z'\in\Z^{n'-n}$, according to whether $z'=0$.
Every such vector has squared norm $\|Bz\|^2+\ell^2\|z'\|^2$.
If $z'\ne0$, integrality implies $\|z'\|\ge1$, so $\|(Bz,\ell z')\|\ge\ell$, with equality when $z=0$ and $z'$ is a standard unit vector.
If $z'=0$ and $z\ne0$, then $(Bz,0)$ ranges over all nonzero vectors of $B\Z^n\times\{0\}$, whose minimum norm is $\lambda_1(B\Z^n)$.
Taking the minimum over both cases proves $\lambda_1(B'\Z^{n'})=\min\{\lambda_1(B\Z^n),\ell\}$, and because $\ell>\gamma d\ge d$, this minimum is at most $d$ if and only if $\lambda_1(B\Z^n)\le d$, and greater than $\gamma d$ if and only if $\lambda_1(B\Z^n)>\gamma d$.
\end{proof}

\subsection{Randomized algorithms and protocols}\label{sec:algorithms}

Our fine-grained worst-case hypothesis in \cref{thm:main} concerns randomized algorithms for $\GapSVP_\gamma$ that never err on YES inputs.

\begin{definition}[One-sided error]\label{def:one-sided}
A randomized algorithm for $\GapSVP_\gamma$ has \emph{one-sided error} if it outputs YES with probability $1$ on every YES input and outputs NO with probability at least $2/3$ on every NO input.
\end{definition}

A $\mathrm{coNTIME}$ protocol certifies NO instances of a promise problem: every NO instance admits a certificate accepted by a deterministic verifier, whereas no certificate makes the verifier accept a YES instance.

\begin{definition}[$\mathrm{coNTIME}$ protocols]\label{def:protocol}
A promise problem has a \emph{$\mathrm{coNTIME}$ protocol with a $T$-time verifier} if there is a deterministic algorithm $V$ that runs in time $T(x)$ on every input $x$ and certificate string $c$, and satisfies
\[
  \forall x\in\mathrm{NO}\ \exists c\quad V(x,c)=1
  \qquad\text{and}\qquad
  \forall x\in\mathrm{YES}\ \forall c\quad V(x,c)=0 .
\]
\end{definition}

\subsection{Hash functions and average-case complexity}\label{sec:hash-avg}

We consider keyed families of polynomial-time functions that compress their inputs by one bit and resist collision finding at infinitely many key lengths.

\begin{definition}[Hash families]\label{def:hash}
A \emph{hash family} assigns to each key $K\in\{0,1\}^N$ a function $H_K\colon\{0,1\}^{\ell(N)}\to\{0,1\}^{\ell(N)-1}$, where $\ell(N)$ is polynomially bounded and computable in polynomial time from $1^N$, and $H_K(x)$ is computable in polynomial time from $(K,x)$.
A \emph{collision} for $K$ is a pair of distinct inputs $(x,y)$ with $H_K(x)=H_K(y)$.
The family is \emph{infinitely-often collision resistant} if for every uniform probabilistic polynomial-time algorithm $A$ and every $h>0$, infinitely many $N$ satisfy
\[
  \Pr_{K\sim U_N,\,A}\bigl[A(K)\text{ is a collision for }K\bigr]<N^{-h}.
\]
\end{definition}

In average-case complexity, a language is paired with an input distribution at each length; $\AvgP$ requires zero-error algorithms that run in polynomial time on average, whereas $\HeurP$ and $\HeurBPP$ allow errors on at most a $1/t$ fraction of inputs in time polynomial in $n$ and $t$.

\begin{definition}[$\DistNP$ and average-case classes~\cite{journal/sicomp/Levin86,journal/fnttcs/BogdanovT06}]\label{def:avgp}
An ensemble $\mathcal D$ assigns to each length $n$ a distribution $\mathcal D_n$ on $\{0,1\}^n$; the uniform ensemble $\Unif$ assigns $U_n$.
Write $\Pi(x)\in\{0,1\}$ for the indicator of $x\in\Pi$.
\begin{enumerate}[(i)]
\item $(\Pi,\mathcal D)\in\DistNP$ if $\Pi\in\mathrm{NP}$ and the cumulative probability $\sum_{x'\preceq x}\mathcal D_n(x')$ in lexicographic order is computable from $x\in\{0,1\}^n$ in time polynomial in $n$.
\item $(\Pi,\mathcal D)\in\AvgP$ if a deterministic algorithm outputs $\Pi(x)$ on every $x$ in time $T(x)$ satisfying, for some $\epsilon>0$ and polynomial $p$,
\[
  \E_{x\sim\mathcal D_n}\bigl[T(x)^\epsilon\bigr]\le p(n)\qquad\text{for every }n.
\]
\item $(\Pi,\mathcal D)\in\HeurBPP$ if a randomized algorithm $A$, given $x\in\{0,1\}^n$ and an integer $t\ge2$, runs in time $\poly(n,t)$ and satisfies
\[
  \Pr_{x\sim\mathcal D_n}\Bigl[\Pr_A\bigl[A(x,t)=\Pi(x)\bigr]<3/4\Bigr]\le\frac1t
  \qquad\text{for every }n\text{ and }t\ge2.
\]
The pair belongs to $\HeurP$ if $A$ can be chosen deterministic.
\end{enumerate}
\end{definition}

Truncating an $\AvgP$ algorithm after polynomially many steps converts rare slow executions into rare errors, showing that zero-error average-case tractability implies heuristic tractability.

\begin{lemma}\label{lem:avgp-heur}
$\AvgP\subseteq\HeurP\subseteq\HeurBPP$.
\end{lemma}
\begin{proof}
To prove $\AvgP\subseteq\HeurP$, we run an $\AvgP$ decider with a polynomial step cutoff and output $0$ on timeout.
Let $D$ decide $\Pi$ in time $T(x)$ with $\E_{x\sim\mathcal D_n}[T(x)^\epsilon]\le p(n)$ as in \cref{def:avgp}(ii).
Fix an integer $m\ge1/\epsilon$ and a polynomial $q(n)\ge1+p(n)$ with positive integer coefficients; since $0<1/m\le\epsilon$, every $T(x)\ge0$ satisfies $T(x)^{1/m}\le1+T(x)^\epsilon$, so $\E_{x\sim\mathcal D_n}[T(x)^{1/m}]\le q(n)$.
Given $x\in\{0,1\}^n$ and $t\ge2$, simulate $D(x)$ for $(tq(n))^m$ steps and return $0$ if it does not halt.
This simulation runs in deterministic time $\poly(n,t)$ and errs only when $T(x)>(tq(n))^m$, whose probability by Markov's inequality is
\[
  \Pr_{x\sim\mathcal D_n}\bigl[T(x)^{1/m}>tq(n)\bigr]
  \le\frac{\E_{x\sim\mathcal D_n}\bigl[T(x)^{1/m}\bigr]}{tq(n)}\le\frac1t.
\]
Hence $(\Pi,\mathcal D)\in\HeurP$, and $\HeurP\subseteq\HeurBPP$ follows immediately from \cref{def:avgp}(iii).
\end{proof}

When an $\mathrm{NP}$ relation guarantees at least one witness for every input, finding a witness is a total search problem in $\mathrm{TFNP}$; its subclass $\mathrm{PWPP}$ captures problems reducible to finding collisions of compressing Boolean circuits.

\begin{definition}[Total NP search problems]\label{def:total}
A \emph{total NP witness relation} is a polynomial-time predicate $V(x,w)$ such that every $x$ admits at least one witness $w$ with $V(x,w)=1$, and every such $w$ has length polynomial in $|x|$.
The problems of finding a valid witness given $x$ form $\mathrm{TFNP}$~\cite{journal/tcs/MegiddoP91}.
In $\mathrm{Collision}$, given a Boolean circuit with more input bits than output bits, one must find two distinct inputs with the same output; the problems in $\mathrm{TFNP}$ that admit a polynomial-time many-one reduction to $\mathrm{Collision}$ form $\mathrm{PWPP}$~\cite{journal/jcss/Jerabek16}.
\end{definition}

To apply the uniform-distribution search-to-decision reduction of Ben-David, Chor, Goldreich, and Luby~\cite{journal/jcss/BenDavidCGL92} in the presentation of Bogdanov and Trevisan~\cite{journal/fnttcs/BogdanovT06}, we record their formulation of heuristic decision and heuristic search parameterized by a real error tolerance $\delta>0$.

\begin{definition}[{Conventions of~\cite[Definitions~2.12--2.15 and 4.3--4.4]{journal/fnttcs/BogdanovT06}}]\label{def:bt}
In this definition, randomized algorithms receive $x\in\{0,1\}^n$ and a tolerance $\delta>0$ encoded by $\lceil1/\delta\rceil$, run in time $\poly(n,1/\delta)$, and satisfy their guarantees for every $n$ and $\delta>0$.
\begin{enumerate}[(i)]
\item A language $\Pi$ satisfies $(\Pi,\Unif)\in\HeurBPP$ if some randomized algorithm $A$ outputs a bit and satisfies
\[
  \Pr_{x\sim U_n}\Bigl[\Pr_A\bigl[A(x,\delta)\ne\Pi(x)\bigr]\ge1/4\Bigr]\le\delta .
\]
\item Given a polynomial-time verifier $V_\Pi$ for $\Pi$ with polynomially bounded witnesses, an algorithm $A$ is a \emph{heuristic search algorithm} for $V_\Pi$ if
\[
  \Pr_{x\sim U_n}\Bigl[x\in\Pi\ \text{ and }\ \Pr_A\bigl[V_\Pi(x,A(x,\delta))=0\bigr]>1/4\Bigr]\le\delta .
\]
\end{enumerate}
\end{definition}

Under the uniform distribution, if every $\mathrm{NP}$ decision problem admits a heuristic decider, then witnesses for every $\mathrm{NP}$ verifier can also be found heuristically.

\begin{theorem}[{\cite[Theorem~4.5]{journal/fnttcs/BogdanovT06}}]\label{lem:bt-search}
If every $\Pi\in\mathrm{NP}$ satisfies $(\Pi,\Unif)\in\HeurBPP$ in the sense of \cref{def:bt}(i), then every $\Pi\in\mathrm{NP}$ has a randomized heuristic search algorithm for its given verifier.
\end{theorem}

Specializing \cref{lem:bt-search} to a total $\mathrm{NP}$ witness relation at constant tolerance $\delta=1/4$ gives a single polynomial-time algorithm that finds a valid witness with probability at least $3/4$ on at least $3/4$ of uniform inputs.

\begin{corollary}\label{lem:uniform-search}
Suppose $(\Pi,\Unif)\in\HeurBPP$ in the sense of \cref{def:avgp}(iii) for every $\Pi\in\mathrm{NP}$.
Then for every total NP witness relation $V$, there is a uniform probabilistic polynomial-time algorithm $S$ satisfying
\[
  \Pr_{x\sim U_n}\Bigl[\Pr_S\bigl[V(x,S(x))=1\bigr]\ge3/4\Bigr]\ge3/4\qquad\text{for every }n.
\]
\end{corollary}
\begin{proof}
We first verify that every $\Pi\in\mathrm{NP}$ satisfies \cref{def:bt}(i) by taking a majority vote of three runs of its decider from \cref{def:avgp}(iii).
Given $(x,\delta)$ with $x\in\{0,1\}^n$, set $t=\max\{2,\lceil1/\delta\rceil\}$, run the decider of \cref{def:avgp}(iii) on $(x,t)$ three times independently, and output the majority bit, in total time $\poly(n,1/\delta)$.
Outside a subset of $\{0,1\}^n$ of $U_n$-measure at most $1/t\le\delta$, each run errs with probability at most $1/4$.
On any remaining input $x$, a wrong majority requires at least two of the three independent runs to err, which by a union bound over the three pairs occurs with probability at most $3(1/4)^2=3/16<1/4$, establishing \cref{def:bt}(i).

We now apply \cref{lem:bt-search} to the language $\Pi_V=\{x\mid\exists w,\ V(x,w)=1\}$ with verifier $V$ at fixed tolerance $\delta=1/4$.
Because $V$ is total, every $x\in\{0,1\}^n$ belongs to $\Pi_V$.
Fixing $\delta=1/4$ in the heuristic search algorithm of \cref{lem:bt-search} therefore gives a uniform probabilistic polynomial-time algorithm $S$ such that
\[
  \Pr_{x\sim U_n}\Bigl[\Pr_S\bigl[V(x,S(x))=1\bigr]<3/4\Bigr]\le1/4,
\]
and taking the complementary event over $x\sim U_n$ proves the corollary.
\end{proof}

\subsection{Discrete Gaussian distributions}\label{sec:gauss}

A discrete Gaussian distribution assigns to each point of a lattice coset a probability proportional to a centered Gaussian weight.
Let $L\subset\R^n$ be a full-rank lattice; a \emph{coset} of $L$ is a translate $L+c$ with $c\in\R^n$.
For any coset $L+c$ and \emph{width} $s>0$, its \emph{Gaussian mass} $\rho_s(L+c)$ and \emph{discrete Gaussian distribution} $D_{L+c,s}$ are defined by
\[
  \rho_s(L+c)=\sum_{x\in L+c}e^{-\pi\|x\|^2/s^2},
  \qquad D_{L+c,s}(x)=\frac{e^{-\pi\|x\|^2/s^2}}{\rho_s(L+c)}
  \quad(x\in L+c).
\]
If $X\sim D_{L,s}$ and $\alpha>0$, then $\alpha X\sim D_{\alpha L,\alpha s}$ because scaling both $x$ and $s$ by $\alpha$ leaves every Gaussian weight unchanged.
Moreover, for any sublattice $\Lambda\subseteq L$ and $c\in L$, conditioning $D_{L,s}$ on the coset $c+\Lambda$ yields $D_{c+\Lambda,s}$.

The smoothing parameter measures the smallest Gaussian width above which nonzero dual lattice points contribute at most $\varepsilon$ in total Gaussian weight.
Formally, for $\varepsilon>0$, the \emph{smoothing parameter} $\eta_\varepsilon(L)$ is the least $s>0$ such that
\[
  \sum_{0\ne w\in L^*}e^{-\pi s^2\|w\|^2}\le\varepsilon .
\]
We repeatedly use three basic properties of the smoothing parameter:
\begin{align}
  \eta_\varepsilon(\alpha L)&=\alpha\,\eta_\varepsilon(L)
     &&(\alpha>0),\label{eq:eta-scale}\\
  \eta_{\varepsilon'}(L)&\le\eta_\varepsilon(L)
     &&(\varepsilon'\ge\varepsilon),\label{eq:eta-mono}\\
  \eta_{\varepsilon^a}(L)&\le\sqrt a\,\eta_\varepsilon(L)
     &&(a\ge1).\label{eq:eta-power}
\end{align}
Here~\eqref{eq:eta-scale} follows from $(\alpha L)^*=\alpha^{-1}L^*$, and~\eqref{eq:eta-mono} holds because increasing $\varepsilon$ relaxes the defining inequality.
To verify~\eqref{eq:eta-power}, set $s=\eta_\varepsilon(L)$ and $u_w=e^{-\pi s^2\|w\|^2}$ for $0\ne w\in L^*$; since $\sum_w u_w=\varepsilon$ and $a\ge1$, each normalized term satisfies $(u_w/\varepsilon)^a\le u_w/\varepsilon$, so summing over $0\ne w\in L^*$ gives $\sum_w e^{-\pi(\sqrt a\,s)^2\|w\|^2}=\sum_w u_w^a\le\varepsilon^a$.

The following lemma bounds the upper tail of the norm of a discrete Gaussian sample and gives an upper bound on the smoothing parameter in terms of the dual minimum distance.

\begin{lemma}[{\cite[Corollary~2.5]{conf/stoc/AggarwalBBGKLPSV23}}]\label{lem:source-abb-tail}
For a full-rank lattice $L\subset\R^n$, $s>0$, and $r\ge s\sqrt{n/(2\pi)}$,
\[
  \Pr_{X\sim D_{L,s}}\bigl[\|X\|\ge r\bigr]
  \le\exp\Bigl(-\pi\bigl(r/s-\sqrt{n/(2\pi)}\bigr)^2\Bigr).
\]
Moreover, $\eta_{2^{-n}}(L)\le\sqrt n/\lambda_1(L^*)$.
\end{lemma}

Expressing the tail radius in multiples of $s$ and applying the smoothing bound to $L^*$ gives the simplified estimates used throughout our proofs.

\begin{corollary}\label{lem:tail}
For a full-rank lattice $L\subset\R^n$, $s>0$, and $R\ge\sqrt n$,
\[
   \Pr_{X\sim D_{L,s}}\bigl[\|X\|\ge Rs\bigr]\le e^{-R^2}
   \qquad\text{and}\qquad
   \eta_{2^{-n}}(L^*)\le \frac{\sqrt n}{\lambda_1(L)}.
\]
\end{corollary}
\begin{proof}
We deduce both bounds from \cref{lem:source-abb-tail}.
Setting $r=Rs$ with $R\ge\sqrt n$ gives $\sqrt{n/(2\pi)}\le R/\sqrt{2\pi}$, and hence
\[
  \pi\bigl(R-\sqrt{n/(2\pi)}\bigr)^2
  \ge\pi\Bigl(1-\frac1{\sqrt{2\pi}}\Bigr)^2 R^2
  =\Bigl(\sqrt\pi-\frac1{\sqrt2}\Bigr)^2 R^2\ge R^2.
\]
Substituting this into \cref{lem:source-abb-tail} yields the first inequality, and applying the second claim of \cref{lem:source-abb-tail} to $L^*$ with $(L^*)^*=L$ yields the second.
\end{proof}

Above the smoothing parameter of a full-rank lattice $\Lambda=C\Z^n$, every coset $\Lambda+c$ has Gaussian mass close to $s^n/\det(\Lambda)$, where $\det(\Lambda)=|\det C|$ is independent of the choice of basis.

\begin{lemma}[{\cite[Lemma~2.6]{conf/pkc/GeniseMPW20}}]\label{lem:shifted-mass}
Let $\Lambda\subset\R^n$ be a full-rank lattice, $0<\varepsilon<1$, and $s\ge\eta_\varepsilon(\Lambda)$.
Then for every $c\in\R^n$,
\[
  (1-\varepsilon)\frac{s^n}{\det(\Lambda)}
  \le \rho_s(\Lambda+c)\le
  (1+\varepsilon)\frac{s^n}{\det(\Lambda)} .
\]
\end{lemma}
\begin{proof}
We reduce to the unit-width case $s=1$ proved in~\cite[Lemma~2.6]{conf/pkc/GeniseMPW20} by rescaling $\Lambda$.
By~\eqref{eq:eta-scale}, $\eta_\varepsilon(\Lambda/s)=\eta_\varepsilon(\Lambda)/s\le1$.
Applying the unit-width bound to the lattice $\Lambda/s$ with shift $c/s$, and substituting $\rho_1(\Lambda/s+c/s)=\rho_s(\Lambda+c)$ and $\det(\Lambda/s)=\det(\Lambda)/s^n$, yields the lemma.
\end{proof}

Above the smoothing parameter of a sublattice $\Lambda\subseteq L$, reducing a discrete Gaussian on $L$ modulo $\Lambda$ produces a nearly uniform coset, and signed sums of independent discrete Gaussians on fixed cosets of $\Lambda$ remain close to a discrete Gaussian; our sampler in \cref{sec:sampling} uses both properties.

\begin{lemma}\label{lem:gaussian}
Let $\Lambda\subseteq L\subset\R^n$ be full-rank lattices, $0<\varepsilon<1/2$, and $s>0$.
\begin{enumerate}[(i)]
\item If $s\ge\eta_\varepsilon(\Lambda)$ and $X\sim D_{L,s}$, then
\[
  \SD\bigl(X+\Lambda,\ U_{L/\Lambda}\bigr)\le2\varepsilon .
\]
\item Let $j\ge1$ be an integer and $s\ge\sqrt2\,\eta_\varepsilon(\Lambda)$.
For $u_i\in\R^n$ and $\sigma_i\in\{-1,1\}$, let $X_i\sim D_{\Lambda+u_i,s}$ independently for $i=1,\ldots,j$.
Then
\[
  \SD\Bigl(\sum_{i=1}^j\sigma_iX_i,\ D_{\Lambda+\sum_{i=1}^j\sigma_iu_i,\,\sqrt j\,s}\Bigr)\le2(j-1)\varepsilon .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
To prove~(i), we show that the distribution of $X+\Lambda$ reweights $U_{L/\Lambda}$ by factors in $[1-\varepsilon,1+\varepsilon]$.
Because $L$ is the disjoint union of the finitely many cosets $c+\Lambda\in L/\Lambda$, we have $\rho_s(L)=\sum_{c'+\Lambda\in L/\Lambda}\rho_s(\Lambda+c')$, and each coset $c+\Lambda$ has probability $\Pr[X+\Lambda=c+\Lambda]=\rho_s(\Lambda+c)/\rho_s(L)$.
Setting $a(c+\Lambda)=\det(\Lambda)s^{-n}\rho_s(\Lambda+c)$, \cref{lem:shifted-mass} gives $a(c+\Lambda)\in[1-\varepsilon,1+\varepsilon]$, and because $U_{L/\Lambda}$ assigns equal weight to every coset,
\[
  \Pr[X+\Lambda=c+\Lambda]
  =\frac{a(c+\Lambda)U_{L/\Lambda}(c+\Lambda)}{\sum_{c'+\Lambda\in L/\Lambda}a(c'+\Lambda)U_{L/\Lambda}(c'+\Lambda)}.
\]
Applying \cref{lem:reweight} gives $\SD(X+\Lambda,U_{L/\Lambda})\le2\varepsilon$.

To prove~(ii), we reduce to positive signs and proceed by induction on the number of summands.
By symmetry of the Gaussian weight, $-X_i\sim D_{\Lambda-u_i,s}$, so replacing $(\sigma_i,X_i,u_i)$ with $(1,\sigma_iX_i,\sigma_iu_i)$ leaves both the sum and the target distribution unchanged; we therefore assume $\sigma_1=\dots=\sigma_j=1$.
Put $S_m=X_1+\dots+X_m$ and $P_m=D_{\Lambda+u_1+\dots+u_m,\sqrt m\,s}$ for $1\le m\le j$.
We prove $\SD(S_m,P_m)\le2(m-1)\varepsilon$ by induction on $m$; the base case $m=1$ holds with equality because $S_1\sim P_1$.

For the induction step, fix $m<j$ assuming $\SD(S_m,P_m)\le2(m-1)\varepsilon$, and draw $S'_m\sim P_m$ independently of $X_{m+1}$.
For any $z\in\Lambda+u_1+\dots+u_{m+1}$ and $x\in\Lambda+u_{m+1}$, the difference $z-x$ lies in $\Lambda+u_1+\dots+u_m$, so summing over $X_{m+1}=x$ gives
\[
  \Pr[S'_m+X_{m+1}=z]\ \propto\
  \sum_{x\in\Lambda+u_{m+1}}\exp\Bigl(-\frac{\pi}{s^2}\Bigl(\|x\|^2+\frac{\|z-x\|^2}{m}\Bigr)\Bigr).
\]
Completing the square in $x$ yields
\[
  \|x\|^2+\frac{\|z-x\|^2}{m}
  =\frac{\|z\|^2}{m+1}+\Bigl(1+\frac1m\Bigr)\Bigl\|x-\frac{z}{m+1}\Bigr\|^2,
\]
so $\Pr[S'_m+X_{m+1}=z]$ is proportional to
\[
  P_{m+1}(z)\,\rho_{s\sqrt{m/(m+1)}}\Bigl(\Lambda+u_{m+1}-\frac{z}{m+1}\Bigr).
\]
Because $m\ge1$, we have $s\sqrt{m/(m+1)}\ge s/\sqrt2\ge\eta_\varepsilon(\Lambda)$, so \cref{lem:shifted-mass} shows that the second factor equals a constant independent of $z$ times a factor in $[1-\varepsilon,1+\varepsilon]$.
Thus \cref{lem:reweight} gives $\SD(S'_m+X_{m+1},P_{m+1})\le2\varepsilon$, and adding the independent variable $X_{m+1}$ cannot increase statistical distance by~\eqref{eq:sd-map}, so the triangle inequality yields
\[
  \SD(S_{m+1},P_{m+1})
  \le\SD(S_m+X_{m+1},S'_m+X_{m+1})+\SD(S'_m+X_{m+1},P_{m+1})
  \le\SD(S_m,P_m)+2\varepsilon\le2m\varepsilon.\qedhere
\]
\end{proof}

Convolving a discrete Gaussian above the smoothing parameter with independent continuous Gaussian noise smooths out the lattice structure, producing a density that is pointwise close to the standard normal density; we adapt the calculation of~\cite[Claim~3.9]{journal/jacm/Regev09} to our parameters for use in \cref{sec:moment}.

\begin{lemma}\label{lem:smooth-density}
Let $\Lambda\subset\R^n$ be a full-rank lattice with $\eta_\varepsilon(\Lambda)\le1/\sqrt2$ for $0<\varepsilon<1/2$.
Let $W\sim D_{\Lambda,1}$ and let $Z$ be an independent standard normal vector in $\R^n$.
If $f$ is the density of $\sqrt\pi\,W+Z/\sqrt2$ and $\phi(x)=(2\pi)^{-n/2}e^{-\|x\|^2/2}$, then $|f(x)/\phi(x)-1|\le4\varepsilon$ for every $x\in\R^n$.
\end{lemma}
\begin{proof}
We express $f(x)/\phi(x)$ as a ratio of shifted Gaussian masses on $\Lambda$ and bound both by \cref{lem:shifted-mass}.
Because $Z/\sqrt2$ has density $\pi^{-n/2}e^{-\|y\|^2}$ at $y\in\R^n$, conditioning on $W=w$ gives
\[
  f(x)=\frac{\pi^{-n/2}}{\rho_1(\Lambda)}\sum_{w\in\Lambda}e^{-\pi\|w\|^2-\|x-\sqrt\pi w\|^2}.
\]
Completing the square in the exponent via
\[
  \pi\|w\|^2+\|x-\sqrt\pi w\|^2
  =2\pi\Bigl\|w-\frac{x}{2\sqrt\pi}\Bigr\|^2+\frac{\|x\|^2}{2}
\]
and dividing by $\phi(x)=(2\pi)^{-n/2}e^{-\|x\|^2/2}$ cancels $e^{-\|x\|^2/2}$, leaving
\[
  \frac{f(x)}{\phi(x)}
  =2^{n/2}\,\frac{\rho_{1/\sqrt2}\bigl(\Lambda-x/(2\sqrt\pi)\bigr)}{\rho_1(\Lambda)}.
\]
Both widths $1/\sqrt2$ and $1$ are at least $\eta_\varepsilon(\Lambda)$, so \cref{lem:shifted-mass} implies that both $2^{n/2}\rho_{1/\sqrt2}(\Lambda-x/(2\sqrt\pi))$ and $\rho_1(\Lambda)$ lie in $[(1-\varepsilon)/\det(\Lambda),(1+\varepsilon)/\det(\Lambda)]$.
Their ratio therefore lies between $(1-\varepsilon)/(1+\varepsilon)\ge1-2\varepsilon$ and $(1+\varepsilon)/(1-\varepsilon)=1+2\varepsilon/(1-\varepsilon)\le1+4\varepsilon$, since $\varepsilon<1/2$.
\end{proof}

\subsection{Sampling at very large widths}\label{sec:leaf}

At the leaves of our recursive sampler in \cref{sec:sampling}, we sample directly at widths above $2^{n^2}\eta_{2^{-16n}}(L)$ by running Klein's algorithm on an LLL-reduced basis.
For a basis $b_1,\ldots,b_n\in\Q^n$, let $b_i^*$ denote the component of $b_i$ orthogonal to $\operatorname{span}(b_1,\ldots,b_{i-1})$, so that the Gram--Schmidt vectors satisfy
\[
  b_i=b_i^*+\sum_{j<i}\mu_{ij}b_j^*,
  \qquad \mu_{ij}=\frac{\langle b_i,b_j^*\rangle}{\|b_j^*\|^2}.
\]
The basis is \emph{LLL-reduced} if $|\mu_{ij}|\le1/2$ for all $j<i$ and $\|b_{i+1}^*\|^2+\mu_{i+1,i}^2\|b_i^*\|^2\ge\frac34\|b_i^*\|^2$ for all $1\le i<n$, which together imply $\|b_{i+1}^*\|^2\ge(3/4-1/4)\|b_i^*\|^2=\frac12\|b_i^*\|^2$.

An LLL-reduced basis of any full-rank rational lattice can be computed in polynomial time.

\begin{theorem}[{\cite[Theorem~10]{chapter/lll/Nguyen10}}]\label{thm:lll}
Given a basis $b_1,\ldots,b_n\in\Q^n$ of a full-rank lattice, one can compute an LLL-reduced basis of the same lattice in time polynomial in $n$ and the maximum bit length of an input coordinate.
\end{theorem}

Klein's algorithm draws each integer coordinate from a one-dimensional shifted discrete Gaussian; at widths at least $1$, rejection sampling over dyadic shells implements this draw exactly in expected polynomial time (for related samplers, see~\cite[Section~5.1]{conf/stoc/BrakerskiLPRS13}, \cite[Algorithm~D]{journal/toms/Karney16}, and~\cite[Lemma~5.6]{preprint/arxiv/Kim26}).

\begin{lemma}[Sampling on the integers]\label{lem:integer-gaussian}
Let $c\in\Q$ and $h\ge1$ with $h^2\in\Q$.
Given $(c,h^2)$, a randomized algorithm $A$ samples from the discrete Gaussian on $\Z$ with center $c$ and width $h$ in expected time polynomial in $|c,h^2|$; that is,
\[
  \Pr_A\bigl[A(c,h^2)=z\bigr]=\frac{e^{-\pi(z-c)^2/h^2}}{\rho_h(\Z-c)}\qquad(z\in\Z).
\]
\end{lemma}
\begin{proof}
We first define one rejection-sampling trial and show that conditioning on acceptance yields the target distribution with a constant acceptance probability.
Find the least power of two $H\ge h$ by comparing squares (so $h\le H<2h$), and repeat the following independent trial until acceptance:
\begin{enumerate}[1.]
\item Flip a fair coin until the first tail and let $k\ge0$ be the number of heads.
\item Draw $z$ uniformly from the $2H$ integers in $(c-(k+1)H,\,c-kH]\cup(c+kH,\,c+(k+1)H]$.
\item Accept and output $z$ with probability $2^k e^{-\pi(z-c)^2/h^2}$.
\end{enumerate}
Each half-open interval in step~2 has integer length $H$ and therefore contains exactly $H$ integers; since $2H$ is a power of two, $\log(2H)$ fair bits choose $z$ uniformly.
Because $|z-c|\ge kH\ge kh$, the acceptance probability in step~3 is at most $2^k e^{-\pi k^2}\le1$.
As $k$ ranges over $\{0,1,\dots\}$, the shells in step~2 partition $\R$, so each $z\in\Z$ belongs to the shell of a unique $k$ and is output in a single trial with probability
\[
  \frac{2^{-k-1}}{2H}\cdot 2^k e^{-\pi(z-c)^2/h^2}
  =\frac{e^{-\pi(z-c)^2/h^2}}{4H}.
\]
Conditioning on acceptance therefore produces the exact discrete Gaussian weight on $\Z$.
Moreover, because $\lfloor c+h\rfloor-\lfloor c-h\rfloor\ge\lfloor2h\rfloor\ge h$, at least $h$ integers lie in $(c-h,c+h]$ and each contributes weight at least $e^{-\pi}$ to $\rho_h(\Z-c)$; since $H<2h$, a trial accepts with probability $\rho_h(\Z-c)/(4H)\ge e^{-\pi}/8$.

To implement step~3 exactly using an almost surely finite number of coin flips, we compare the acceptance probability against an independent uniform variable $U\in[0,1)$ revealed one bit at a time.
In round $t\ge1$, the first $t$ bits place $U$ in a dyadic interval of length $2^{-t}$, and we compute a rational interval of length at most $2^{-t}$ enclosing $2^k e^{-\pi(z-c)^2/h^2}$.
If the two intervals are disjoint, we halt and accept if and only if $U$ lies below the acceptance interval; if they overlap, we proceed to round $t+1$.

We compute the enclosing rational interval in round $t$ via truncated series for $\pi$ and the exponential function.
Because $|z-c|\le(k+1)H<2(k+1)h$, the exponent satisfies $\pi(z-c)^2/h^2<4\pi(k+1)^2$.
Since $y\mapsto e^{-y}$ is $1$-Lipschitz on $[0,\infty)$, approximating $\pi$ to $t+k+O(\log(k+2))$ bits via $\pi/4=\arctan(1/2)+\arctan(1/3)$ gives a nonnegative rational approximation $y$ to $\pi(z-c)^2/h^2$ such that $|e^{-y}-e^{-\pi(z-c)^2/h^2}|\le2^{-t-k-3}$.
Truncating the Taylor series of $e^{-y}$ after $r=\max\{\lceil6y\rceil,t+k+3\}$ terms incurs error at most $y^r/r!\le(ey/r)^r\le2^{-t-k-3}$ since $6>2e$.
Multiplying by $2^k$ makes the combined approximation error at most $2^{-t-2}$, giving an enclosing rational interval of length $2^{-t-1}\le2^{-t}$ using $O((k+1)^2+t)$ series terms of bit length $\poly(|c,h^2|,k,t)$.

Finally, we bound the expected running time of each trial and of the full algorithm.
Given $(k,z)$, the two intervals of length at most $2^{-t}$ can overlap only if $U$ falls within $2^{1-t}$ of $2^k e^{-\pi(z-c)^2/h^2}$, which occurs with probability at most $4\cdot2^{-t}$.
Since $\Pr[k\ge t]=2^{-t}$ as well, both $k$ and the round count have exponentially decaying tails, so each trial runs in expected time $\poly(|c,h^2|)$, and the constant lower bound $e^{-\pi}/8$ on acceptance yields the same expected polynomial time bound overall.
\end{proof}

Given an exact one-dimensional integer Gaussian oracle, Klein's randomized nearest-plane algorithm samples sequentially along the Gram--Schmidt vectors to approximate $D_{L,\sigma}$.

\begin{theorem}[{\cite[Theorem~1 and Algorithm~2]{conf/asiacrypt/DucasN12}}]\label{thm:dn}
Let $B=(b_1,\ldots,b_n)\in\Z^{n\times n}$ be a basis of $L$ and let $\sigma>0$.
For $i=n,\ldots,1$ in descending order, Klein's algorithm uses an oracle to draw $y_i\in\Z$ exactly from the discrete Gaussian on $\Z$ with center $-\sum_{j>i}\mu_{ji}y_j$ and width $\sigma/\|b_i^*\|$, and returns $By$.
For every integer $\lambda\ge1$,
\[
  \sigma\ge\bigl(\max_i\|b_i^*\|\bigr)\,\eta_{2^{-\lambda}/(2n)}(\Z)
  \quad\Longrightarrow\quad
  \SD\bigl(By,\ D_{L,\sigma}\bigr)<2^{-\lambda}.
\]
\end{theorem}

Combining LLL basis reduction with Klein's algorithm and a coefficient cutoff gives a base-case sampler that runs in expected polynomial time on every input and closely approximates $D_{L,s}$ whenever $s\ge2^{n^2}\eta_{2^{-16n}}(L)$.

\begin{lemma}[Sampling at very large widths]\label{lem:leaf}
Let $B\in\Q^{n\times n}$ be nonsingular and let $s>0$ satisfy $s^2\in\Q$.
Given $(B,s^2)$, a randomized algorithm outputs $z\in\Z^n$ of bit length polynomial in $|B,s^2|$ in expected polynomial time on every input, and for $L=B\Z^n$ and all sufficiently large $n$,
\[
  s\ge2^{n^2}\eta_{2^{-16n}}(L)\quad\Longrightarrow\quad\SD\bigl(Bz,\ D_{L,s}\bigr)\le2^{-16n}.
\]
\end{lemma}
\begin{proof}
We define the algorithm by LLL-reducing $B$ and running Klein's algorithm with explicit width and coefficient cutoffs:
\begin{enumerate}[1.]
\item Compute an LLL-reduced basis $C=(b_1,\ldots,b_n)$ of $L$ by \cref{thm:lll}.
\item If $s^2<(16n)^2\max_i\|b_i^*\|^2$, return $z=0$.
\item For $i=n,\ldots,1$, use \cref{lem:integer-gaussian} to draw $y_i\in\Z$ with center $-\sum_{j>i}\mu_{ji}y_j$ and squared width $s^2/\|b_i^*\|^2$; if $|y_i|>\lceil16ns\|C^{-1}\|_{\mathrm F}\rceil$, where $\|\cdot\|_{\mathrm F}$ is the Frobenius norm, abort and return $z=0$.
\item Return $z=B^{-1}Cy$.
\end{enumerate}

We first verify that the algorithm outputs an integer vector of polynomial bit length in expected polynomial time on every input.
Because $B$ and $C$ generate the same lattice $L$, the change-of-basis matrix $B^{-1}C$ has integer entries, and rational linear algebra computes $C$, the Gram--Schmidt coefficients $\mu_{ji}$, the squared lengths $\|b_i^*\|^2$, and $C^{-1}$ in polynomial time.
Since $(16ns\|C^{-1}\|_{\mathrm F})^2$ is rational, binary search finds the exact integer cutoff $\lceil16ns\|C^{-1}\|_{\mathrm F}\rceil$ in polynomial time.
Passing step~2 guarantees $s/\|b_i^*\|\ge16n\ge1$ for every $i$, and the cutoff in step~3 keeps the bit lengths of all retained $y_i$, all subsequent centers, and $z=B^{-1}Cy$ polynomial in $|B,s^2|$, so each of the at most $n$ calls to \cref{lem:integer-gaussian} runs in expected time $\poly(|B,s^2|)$.

Assume now that $s\ge2^{n^2}\eta_{2^{-16n}}(L)$ and $n$ is sufficiently large; we show that step~2 never aborts.
The vector $b_n^*/\|b_n^*\|^2$ is orthogonal to $b_1,\ldots,b_{n-1}$ and has inner product $1$ with $b_n$, so it belongs to $L^*\setminus\{0\}$.
Its term in the sum defining $\eta=\eta_{2^{-16n}}(L)$ therefore satisfies $e^{-\pi\eta^2/\|b_n^*\|^2}\le2^{-16n}<e^{-\pi}$, which implies $\|b_n^*\|\le\eta$.
Iterating the LLL bound $\|b_i^*\|^2\le2\|b_{i+1}^*\|^2$ gives
\[
  16n\max_i\|b_i^*\|\le16n\,2^{(n-1)/2}\eta<2^{n^2}\eta\le s
\]
for all sufficiently large $n$, so the test in step~2 always passes.

We next bound the statistical distance without the cutoff in step~3 by clearing denominators and applying \cref{thm:dn}.
Pick an integer $D\ge1$ such that $DC\in\Z^{n\times n}$; replacing $(C,s)$ by $(DC,Ds)$ scales each $b_i^*$ by $D$, leaves every $\mu_{ji}$ and every width $s/\|b_i^*\|$ unchanged, and therefore preserves the distribution of $y$.
Set $\lambda=16n+1$, so $2^{-\lambda}/(2n)=2^{-16n-2}/n\ge2^{-20n}$.
Since $\Z^*=\Z$ and $\lambda_1(\Z)=1$, \cref{lem:tail} gives $\eta_{1/2}(\Z)\le1$, and~\eqref{eq:eta-mono} and~\eqref{eq:eta-power} yield
\[
  \eta_{2^{-\lambda}/(2n)}(\Z)\le\eta_{2^{-20n}}(\Z)\le\sqrt{20n}\,\eta_{1/2}(\Z)\le16n .
\]
Hence $Ds\ge(\max_i\|Db_i^*\|)\eta_{2^{-\lambda}/(2n)}(\Z)$, so \cref{thm:dn} gives $\SD(DCy,D_{DL,Ds})<2^{-16n-1}$, and dividing by $D$ gives $\SD(Cy,D_{L,s})<2^{-16n-1}$.

Finally, we restore the coefficient cutoff in step~3 and bound the extra error by \cref{lem:tail}.
Define $f\colon L\to L$ by $f(x)=0$ if $\|C^{-1}x\|_\infty>\lceil16ns\|C^{-1}\|_{\mathrm F}\rceil$ and $f(x)=x$ otherwise; coupling the draws up to the first cutoff violation shows that the algorithm outputs $Bz=f(Cy)$.
By Cauchy--Schwarz, $\|C^{-1}x\|_\infty\le\|C^{-1}\|_{\mathrm F}\|x\|$, so $f(x)=x$ whenever $\|x\|\le16ns$.
For $X\sim D_{L,s}$, combining~\eqref{eq:sd-map}, \eqref{eq:sd-coupling}, and \cref{lem:tail} gives
\begin{align*}
  \SD(Bz,X)&\le\SD\bigl(f(Cy),f(X)\bigr)+\SD\bigl(f(X),X\bigr)\\
  &\le\SD(Cy,X)+\Pr[\|X\|>16ns]
   \le2^{-16n-1}+e^{-(16n)^2}\le2^{-16n}.\qedhere
\end{align*}
\end{proof}

\section{Collision-resistant hashing}\label{sec:hashing}

We prove \cref{thm:main} by contradiction in two main steps.
Assuming a collision finder that succeeds at all sufficiently large key lengths for our hash family $\Hfam$ (\cref{sec:hash}), we construct a recursive discrete Gaussian sampler (\cref{sec:sampling}) and feed dual-lattice samples into a polynomial moment test (\cref{sec:moment}) to decide $\GapSVP_\gamma$ with one-sided error (\cref{sec:proof-main}).

\subsection{The hash family}\label{sec:hash}

Our hash functions map an input string to a modular sum of vectors selected from $k$ lookup tables, while encoding the lattice rank $n$ and the table count $k$ uniquely in the key length $N$ so that a single collision finder applies across all ranks and recursion stages.

\begin{definition}[The family $\Hfam$]\label{def:family}
For an integer $n\ge1$ and a power of two $k\ge2$, set
\[
 q=\begin{cases}
      2k & \text{if } k<n^3,\\
      2^{n^2} & \text{if } k\ge n^3,
    \end{cases}
 \qquad
 e=\left\lceil\frac{n\log q+1}{k}\right\rceil,\qquad
 N=\bigl(2((n+k)^4+k)+1\bigr)2^e .
\]
Parse a key $K\in\{0,1\}^N$ as $k$ tables $T_1,\dots,T_k$, each holding $2^e$ entries in $(\Z/q\Z)^n$ encoded in $n\log q$ bits per entry, followed by unused bits.
Set $\ell(N)=ke$, split $x\in\{0,1\}^{ke}$ into $k$ indices $x_1,\dots,x_k\in\{0,1\}^e$, and let $H_K(x)\in\{0,1\}^{ke-1}$ encode $\sum_{i=1}^k T_i[x_i]\in(\Z/q\Z)^n$ in $n\log q$ bits padded with trailing zeros to length $ke-1$.
At every key length $N$ not of this form, set $\ell(N)=2$ and let $H_K$ return the first input bit.
\end{definition}

Because each encoded key length $N$ determines $(n,k)$ uniquely and $q$ is a power of two, $\Hfam$ is an efficiently computable one-bit-compressing hash family whose uniform keys populate all table slots independently and uniformly with $\log N=O(n\log q/k+\log(n+k))$.

\begin{lemma}\label{lem:family}
The following holds:
\begin{enumerate}[(i)]
\item $\Hfam$ is a hash family in the sense of \cref{def:hash}, with $\ell(N)\le2N$ for every $N\ge1$.
\item At any length $N$ given by the formula in \cref{def:family}, a key $K\sim U_N$ gives $k2^e$ independent uniform entries in $(\Z/q\Z)^n$.
\item For every pair $(n,k)$ in \cref{def:family},
\begin{equation}\label{eq:key-size}
 \log N=O\!\left(\frac{n\log q}{k}+\log(n+k)\right).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We first check that the $k$ tables fit inside an $N$-bit key and that the hash output compresses the $ke$-bit input by one bit.
When $k<n^3$, we have $\log q=\log(2k)\le k$ since $k\ge2$, giving $kn\log q\le k^2n$; when $k\ge n^3$, we have $kn\log q=kn^3$.
In both cases, the total number of table bits satisfies
\[
 k2^e n\log q\le(n+k)^4 2^e<N,
\]
and the definition of $e$ ensures $ke\ge n\log q+1$, so the $n\log q$-bit modular sum fits within $ke-1$ output bits.

We next show that $(n,k)$ and $\ell(N)$ can be recovered uniquely from $1^N$ in time polynomial in $N$, proving~(i).
Because $2((n+k)^4+k)+1$ is odd, $e$ can only be the exponent of $2$ in the prime factorization of $N$.
For any valid pair $(n,k)$, subtracting $1$ from the odd part $N/2^e$ and dividing by $2$ yields $(n+k)^4+k$; since $0<k<n+k$ implies
\[
 (n+k)^4<(n+k)^4+k<(n+k+1)^4,
\]
its integer fourth root equals $n+k$, from which subtracting $(n+k)^4$ recovers $k$ and subtracting $k$ from $n+k$ recovers $n$.
Checking that $n\ge1$, that $k\ge2$ is a power of two, and that $e$ matches the formula in \cref{def:family} (falling back to $\ell(N)=2$ if any check fails) computes $\ell(N)$ in time $\poly(N)$, and evaluating $H_K(x)$ requires only table lookups and modular additions in time $\poly(N)$.
Finally, at encoded lengths $e\le2^e$ and $k<2((n+k)^4+k)+1$ give $\ell(N)=ke<N\le2N$, while at all other lengths $\ell(N)=2\le2N$.

We finally establish the table uniformity in~(ii) and the key-length bound in~(iii).
Because $q$ is a power of two, each disjoint block of $n\log q$ bits in $K$ represents an element of $(\Z/q\Z)^n$ bijectively, so $K\sim U_N$ makes all $k2^e$ table entries independent and uniform, proving~(ii).
For~(iii), the odd factor in $N$ is at most $4(n+k)^4$, so $\log N\le e+2+4\log(n+k)$, and substituting $e\le(n\log q)/k+2$ yields~\eqref{eq:key-size}.
\end{proof}

For any collision $(x, y)$ at a key length encoding $(n, k)$, canceling the terms with $x_i = y_i$ in $\sum_{i=1}^k T_i[x_i] = \sum_{i=1}^k T_i[y_i]$ yields the identity
\[
  \sum_{i :\, x_i \neq y_i} \bigl(T_i[x_i] - T_i[y_i]\bigr) = 0 \quad \text{in } (\mathbb{Z}/q\mathbb{Z})^n.
\]
We call this identity the \emph{signed relation} of $(x, y)$ and define its \emph{size} to be $2|\{i \mid x_i \neq y_i\}|$, which counts the distinct table positions involved (since $x \neq y$ forces at least one differing block and each differing block contributes two distinct positions in table $T_i$).
Because this size always lies in $\{2, 4, \dots, 2k\}$, an independent uniform guess from this set matches the size of the resulting signed relation with probability $1/k$.

Since every collision yields a signed relation whose size lies in the $k$-element set $\{2, 4, \dots, 2k\}$, an independent uniform guess from this set matches that size with probability $1/k$.

\begin{lemma}\label{lem:hash}
Let $N$ encode $(n,k)$ as in \cref{def:family}, and suppose a probabilistic algorithm $A$ finds a collision for $K\sim U_N$ with probability $p$.
If $j$ is drawn uniformly from $\{2,4,\dots,2k\}$ independently of $K$ and the coins of $A$, then
\[
 \Pr_{K\sim U_N,\,A,\,j}\bigl[A(K)\text{ is a collision whose relation has size }j\bigr]=\frac pk .
\]
\end{lemma}
\begin{proof}
We condition on $K$ and the internal coins of $A$.
Whenever $A(K)$ outputs a valid collision, the size of its signed relation is a fixed element of $\{2, 4, \dots, 2k\}$, so the independent draw $j$ equals that size with conditional probability $1/k$.
Averaging over $K\sim U_N$ and the coins of $A$ gives probability $p/k$.
\end{proof}

\subsection{Sampling with a collision finder}\label{sec:sampling}

We convert a collision finder into a discrete Gaussian sampler by recursively narrowing the sampling width: each stage uses a collision to combine wider lattice samples into a narrower one, starting from the large-width base case of \cref{lem:leaf}.
Consequently, a collision finder succeeding at all large key lengths yields a sampler near the smoothing parameter whose running-time exponent $O(n\log(2k)/k)$ can be made an arbitrarily small multiple of $n$ by fixing $k$ sufficiently large.

\begin{theorem}[Sampler]\label{thm:sampling}
Let $h$ be a fixed positive integer, and suppose a uniform probabilistic polynomial-time algorithm $A$ satisfies, for some $N_{\min}$,
\[
 \Pr_{K\sim U_N,\,A}\bigl[A(K)\text{ is a collision for }K\text{ in }\Hfam\bigr]\ge N^{-h}\qquad\text{for every }N\ge N_{\min} .
\]
For every sufficiently large fixed power of two $k$, there is a randomized algorithm $\mathsf{Samp}$ with the following guarantees for all sufficiently large ranks $n$.
On every input consisting of a nonsingular basis $B\in\Q^{n\times n}$ and a positive rational $s$, $\mathsf{Samp}(B,s)$ returns a point of $L=B\Z^n$ of bit length polynomial in $|B,s|$ in expected time
\[
 2^{O_{A,h}(n\log(2k)/k)+O_{A,h}(\log n\log\log n)}(|B,s|+2)^{O(1)},
\]
where the constants in $O_{A,h}(\cdot)$ depend only on $A$ and $h$, and
\[
 s\ge16\sqrt{k}\,\eta_{2^{-n}}(L)\quad\Longrightarrow\quad
 \SD\bigl(\mathsf{Samp}(B,s),D_{L,s}\bigr)\le2^{-n/2}.
\]
\end{theorem}

\paragraph{The recursion.}
We first define the stage parameters and bound the recursion depth.
Set $k_0=k$ and $k_{i+1}=k_i^2$, and let $a$ be the least index with $k_a\ge n^3$.
For all sufficiently large $n$, we have $k<n^3$, so $a\ge1$ and $n^3\le k_a=k_{a-1}^2<n^6$; since $2^{2^{a-1}}\le k_{a-1}<n^3$, taking logarithms twice gives $a<1+\log(3\log n)=O(\log\log n)$.

At each stage $i\in\{0,\dots,a\}$, we instantiate \cref{def:family} with parameters $(n,k_i)$.
Write $N_i$ for the resulting key length, $m_i$ for the total number of table entries across the $k_i$ tables, and $q_i$ for the modulus (so $q_i=2k_i$ for $i<a$ and $q_a=2^{n^2}$).
Throughout the recursion, we represent each width $t$ by its exact rational square $t^2$ and each lattice vector $Bz\in L$ by its integer coordinate vector $z\in\Z^n$.

The algorithm $\mathsf{Samp}(B,s)$ outputs $\mathsf{Sample}_0(s)$, where each call $\mathsf{Sample}_i(t)$ repeats up to $R_i=100nk_iN_i^h$ independent trials until one succeeds:
\begin{enumerate}[1.]
\item Draw $j$ uniformly from $\{2,4,\dots,2k_i\}$ and set $(t')^2=q_i^2t^2/j$.
\item Obtain $m_i$ lattice points $Bz_1,\dots,Bz_{m_i}$ by independent recursive calls to $\mathsf{Sample}_{i+1}(t')$ if $i<a$, or by independent calls to \cref{lem:leaf} on $(B,(t')^2)$ if $i=a$.
\item Fill the $k_i$ tables in order with $z_r\bmod q_i$ for $1\le r\le m_i$, fill the remaining key bits uniformly and independently, and run $A$ on the resulting key $K\in\{0,1\}^{N_i}$.
\item If $A(K)$ is not a valid collision whose signed relation has size $j$, the trial fails; otherwise, let $r_1,\dots,r_j\in\{1,\dots,m_i\}$ be the distinct table positions in the signed relation with signs $\sigma_1,\dots,\sigma_j\in\{-1,1\}$, and return
\[
 B\left(\frac{1}{q_i}\sum_{l=1}^j\sigma_lz_{r_l}\right).
\]
\end{enumerate}
If all $R_i$ trials fail, $\mathsf{Sample}_i(t)$ returns $0$.
Every returned vector belongs to $L$ because the modular relation in step~4 ensures $\sum_{l=1}^j\sigma_l z_{r_l}\equiv0\pmod{q_i}$, making the parenthesized vector integral.

To analyze the output distribution, we unfold the recursion into a fixed full tree in which every node executes all $R_i$ trials and outputs the result of its first successful trial (or $0$ if none succeeds).
Executing subsequent trials after an earlier success leaves the output distribution unchanged, and in this full tree each stage-$i$ node ($0\le i\le a$) has $R_im_i$ children while the calls to \cref{lem:leaf} form the leaves at depth $a+1$.

We first verify that every internal node stays above the smoothing parameter of $q_iL$ for \cref{lem:gaussian} and every leaf reaches the width threshold $2^{n^2}\eta_{2^{-16n}}(L)$ of \cref{lem:leaf}.

\begin{lemma}[Widths]\label{lem:widths}
If $s\ge16\sqrt k\,\eta_{2^{-n}}(L)$, then every call $\mathsf{Sample}_i(t)$ satisfies $t\ge2\sqrt{k_i}\,\eta_{2^{-16n}}(L)$ and requests child widths $t'\ge\sqrt2\,\eta_{2^{-16n}}(q_iL)$, and every leaf has width at least $2^{n^2}\eta_{2^{-16n}}(L)$.
\end{lemma}
\begin{proof}
We prove $t\ge2\sqrt{k_i}\,\eta_{2^{-16n}}(L)$ and $t'\ge\sqrt2\,\eta_{2^{-16n}}(q_iL)$ across stages $i=0,\dots,a$ by induction on $i$.
Because $2^{-16n}=(2^{-n})^{16}$, \eqref{eq:eta-power} gives $\eta_{2^{-16n}}(L)\le4\eta_{2^{-n}}(L)$, so at the root ($i=0$) we have $s\ge4\sqrt k\,\eta_{2^{-16n}}(L)\ge2\sqrt{k_0}\,\eta_{2^{-16n}}(L)$.
If a stage-$i$ call satisfies $t\ge2\sqrt{k_i}\,\eta_{2^{-16n}}(L)$, then $j\le2k_i$ and~\eqref{eq:eta-scale} yield
\[
 t'=\frac{q_it}{\sqrt j}
 \ge\frac{q_i\cdot2\sqrt{k_i}\,\eta_{2^{-16n}}(L)}{\sqrt{2k_i}}
 =\sqrt2\,q_i\eta_{2^{-16n}}(L)
 =\sqrt2\,\eta_{2^{-16n}}(q_iL).
\]
When $i<a$, substituting $q_i=2k_i=2\sqrt{k_{i+1}}$ gives $t'\ge2\sqrt2\,\sqrt{k_{i+1}}\,\eta_{2^{-16n}}(L)$, completing the induction; when $i=a$, substituting $q_a=2^{n^2}$ gives $t'\ge\sqrt2\,2^{n^2}\eta_{2^{-16n}}(L)\ge2^{n^2}\eta_{2^{-16n}}(L)$ at every leaf.
\end{proof}

Because $k_i$ squares at each stage, the terms $n\log(2k_i)/k_i$ for $i<a$ decay geometrically, keeping the total number of nodes in the recursion tree governed by stage~$0$.

\begin{lemma}[Size of the recursion]\label{lem:size}
For every sufficiently large fixed power of two $k$ and all sufficiently large $n$, every key length satisfies $N_i>n^4$, and the full recursion tree has at most
\[
 2^{O_h(n\log(2k)/k)+O_h(\log n\log\log n)}\le2^n
\]
nodes, with implied constants independent of $k$.
In particular, $k_iN_i^hm_i\le2^n$ for every $0\le i\le a$.
\end{lemma}
\begin{proof}
We first bound $\log N_i$ at each stage and sum these bounds from $i=0$ to $a$.
By \cref{def:family}, every stage satisfies $N_i\ge2(n+k_i)^4>n^4$.
At stage $a$, the index length is $\lceil(n^3+1)/k_a\rceil\le2$ since $k_a\ge n^3$, which together with $k_a<n^6$ gives $\log N_a=O(\log n)$.
For $i<a$, we have $k_i<n^3$ and $q_i=2k_i$, so~\eqref{eq:key-size} gives
\[
 \log N_i=O\!\left(\frac{n\log(2k_i)}{k_i}+\log n\right).
\]
Since $k_{i+1}=k_i^2$, for $k\ge4$ consecutive ratios satisfy
\[
 \frac{\log(2k_{i+1})/k_{i+1}}{\log(2k_i)/k_i}
 =\frac{1+2\log k_i}{k_i(1+\log k_i)}
 \le\frac2{k_i}\le\frac2k\le\frac12,
\]
so $\sum_{i=0}^{a-1}\log(2k_i)/k_i\le2\log(2k)/k$, and summing the $O(\log n)$ terms across $a+1=O(\log\log n)$ stages yields
\[
 \sum_{i=0}^a\log N_i
 =O\!\left(\frac{n\log(2k)}{k}+\log n\log\log n\right).
\]

We now bound the total number of nodes in the full tree using this sum.
Depth $r\in\{0,\dots,a+1\}$ contains $\prod_{i=0}^{r-1}R_im_i$ nodes, so the entire tree has at most $(a+2)\prod_{i=0}^a R_im_i$ nodes.
Because each table entry occupies at least one bit of the key, $m_i\le N_i$, and $k_i<n^6$ gives $R_im_i=100nk_iN_i^hm_i\le100n^7N_i^{h+1}$.
Taking logarithms bounds the log-size of the tree by
\[
 \log(a+2)+(a+1)\log(100n^7)+(h+1)\sum_{i=0}^a\log N_i,
\]
establishing the first displayed bound; since $\log(2k)/k\to0$ as $k\to\infty$, fixing $k$ large enough relative to $h$ bounds the linear term by $n/2$, while the remaining terms are at most $n/2$ for large $n$, giving at most $2^n$ nodes and $k_iN_i^hm_i\le R_im_i\le2^n$.
\end{proof}

Assuming that all child calls of a stage-$i$ node return exact discrete Gaussian samples, we next show that the node's own output is exponentially close to $D_{L,t}$, accounting for the correlation between the size guess $j$ and the width $t'=q_it/\sqrt j$ used to populate the key.

\begin{lemma}[One node with ideal children]\label{lem:node}
Let $k$ and $n$ satisfy \cref{lem:size} with $n^4\ge N_{\min}$, and fix $0\le i\le a$ and $t\ge2\sqrt{k_i}\,\eta_{2^{-16n}}(L)$.
If every child of $\mathsf{Sample}_i(t)$ independently returns an exact sample from $D_{L,t'}$ at its requested width $t'$, then the output $Y$ of $\mathsf{Sample}_i(t)$ satisfies
\[
 \SD(Y,D_{L,t})\le4n^6\cdot2^{-16n}+e^{-50n}.
\]
\end{lemma}
\begin{proof}
We first show that for every fixed guess $j$ in a single trial, the generated key $K$ is within statistical distance $2m_i\cdot2^{-16n}$ of $U_{N_i}$.
As shown in the proof of \cref{lem:widths}, $t'\ge\sqrt2\,\eta_{2^{-16n}}(q_iL)$.
Under the group isomorphism $(\Z/q_i\Z)^n\cong L/(q_iL)$ induced by $z\mapsto Bz$, each table residue $z_r\bmod q_i$ corresponds to the coset $Bz_r+q_iL$ and is within statistical distance $2\cdot2^{-16n}$ of uniform by \cref{lem:gaussian}(i).
Because the $m_i$ samples are conditionally independent given $j$ and the unused key bits are independent and uniform, \cref{lem:family}(ii) and~\eqref{eq:sd-product} give $\SD((K\mid j),U_{N_i})\le2m_i\cdot2^{-16n}$ for every $j$.

We next deduce that all $R_i$ independent trials fail with probability at most $e^{-50n}$.
Averaging the previous bound over $j$ shows that $(j,K)$ lies within statistical distance $2m_i\cdot2^{-16n}$ of an independent pair $(j,K')$ with $K'\sim U_{N_i}$.
Because $N_i>n^4\ge N_{\min}$, the collision finder $A$ succeeds on $K'\sim U_{N_i}$ with probability at least $N_i^{-h}$, so \cref{lem:hash} implies that $A(K')$ returns a collision of relation size $j$ with probability at least $N_i^{-h}/k_i$.
By~\eqref{eq:sd-map} and the bound $k_iN_i^hm_i\le2^n$ of \cref{lem:size} (which gives $2k_iN_i^hm_i\cdot2^{-16n}\le2^{1-15n}\le1/2$), each actual trial succeeds with probability at least
\[
 \frac{N_i^{-h}}{k_i}-2m_i\cdot2^{-16n}\ge\frac{N_i^{-h}}{2k_i}.
\]
Consequently, all $R_i=100nk_iN_i^h$ independent trials fail with probability at most
\[
 \left(1-\frac{N_i^{-h}}{2k_i}\right)^{R_i}
 \le\exp\!\left(-\frac{R_iN_i^{-h}}{2k_i}\right)=e^{-50n}.
\]

We now condition on the event $E$ that at least one trial succeeds and show that the samples in the first successful trial remain independent discrete Gaussians on their cosets.
Condition further on the index of the first successful trial and, within that trial, on its guess $j$, all $m_i$ table residues $(z_r\bmod q_i)_{r=1}^{m_i}$, the unused key bits, and the coins of $A$.
Failures of earlier trials use independent randomness, and the fixed tuple determines $K$ and $A(K)$ (hence success of this trial, the distinct positions $r_1,\dots,r_j$, and the signs $\sigma_1,\dots,\sigma_j$) without further constraining $Bz_1,\dots,Bz_{m_i}$.
Fixing $z_r\bmod q_i$ restricts $Bz_r$ alone to a coset $c_r+q_iL$ with $c_r\in L$, so by \cref{sec:gauss} the samples $Bz_1,\dots,Bz_{m_i}$ remain conditionally independent with laws $D_{c_r+q_iL,t'}$.

Finally, we apply \cref{lem:gaussian}(ii) to the $j$ selected distinct samples and combine with the failure probability $\Pr[\neg E]\le e^{-50n}$.
The signed modular relation implies $\sum_{l=1}^j\sigma_l c_{r_l}\in q_iL$, so the sum coset is $q_iL$, and because $t'\ge\sqrt2\,\eta_{2^{-16n}}(q_iL)$ and $j\le2k_i<2n^6$, \cref{lem:gaussian}(ii) gives
\[
 \SD\Bigl(\sum_{l=1}^j\sigma_lBz_{r_l},\,D_{q_iL,\sqrt j\,t'}\Bigr)
 \le2(j-1)\cdot2^{-16n}\le4n^6\cdot2^{-16n}.
\]
Dividing by $q_i$ maps $D_{q_iL,\sqrt j\,t'}$ to $D_{L,t}$ since $\sqrt j\,t'=q_it$ and does not increase statistical distance by~\eqref{eq:sd-map}.
Because this bound holds for every conditioning tuple inside $E$, averaging gives $\SD((Y\mid E),D_{L,t})\le4n^6\cdot2^{-16n}$, and the law of total probability yields $\SD(Y,D_{L,t})\le\SD((Y\mid E),D_{L,t})+\Pr[\neg E]\le4n^6\cdot2^{-16n}+e^{-50n}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:sampling}]
Assuming first that $s\ge16\sqrt k\,\eta_{2^{-n}}(L)$, we bound $\SD(\mathsf{Samp}(B,s),D_{L,s})$ by replacing each node of the full recursion tree with an exact draw from $D_{L,t}$, proceeding bottom-up from the leaves to the root.
When replacing a node, condition on the guesses made at all of its strict ancestors; those guesses fix the width $t$ passed to the node (which satisfies \cref{lem:widths}) while leaving all randomness inside and outside the node's subtree independent.
Under this conditioning, replacing a leaf changes its output distribution by at most $2^{-16n}$ (\cref{lem:leaf}), and replacing an internal node---whose children have already been replaced by independent exact samples---changes its output distribution by at most $4n^6\cdot2^{-16n}+e^{-50n}$ (\cref{lem:node}).

We propagate each single-node error bound to the root output and sum across the tree.
Given the ancestor guesses, the root output is a fixed randomized function of the node's output whose remaining randomness comes independently from outside the node's subtree, so~\eqref{eq:sd-map} bounds the shift in the root output distribution by the node's local error; averaging over the ancestor guesses preserves the same bound unconditionally.
Once the root itself is replaced, the output distribution is exactly $D_{L,s}$, so summing over the at most $2^n$ nodes (\cref{lem:size}) by the triangle inequality gives, for sufficiently large $n$,
\[
 \SD\bigl(\mathsf{Samp}(B,s),D_{L,s}\bigr)
 \le2^n\bigl((4n^6+1)2^{-16n}+e^{-50n}\bigr)
 \le2^{-n/2}.
\]

We next show that on every input $(B,s)$---even when $s$ is below the smoothing threshold---the output has bit length polynomial in $|B,s|$.
Every squared width $(t')^2$ reached in the tree equals $s^2$ multiplied by at most $a+1=O(\log\log n)$ rational factors $q_i^2/j$ with $q_i\le2^{n^2}$ and $j<2n^6$; since $n\le|B,s|$, every leaf input $(B,(t')^2)$ has bit length $\poly(|B,s|)$, so \cref{lem:leaf} produces leaf coordinate vectors of bit length $\poly(|B,s|)$.
Each internal node returns either $0$ or a coordinate vector whose $\ell_\infty$ norm is at most $(j/q_i)\max_l\|z_{r_l}\|_\infty$, where $j\le2k_i=q_i$ for $i<a$ and $j\le2k_a<2n^6\le2^{n^2}=q_a$ for large $n$, so the $\ell_\infty$ norm never grows on the way to the root and $Bz$ has bit length $\poly(|B,s|)$.

Finally, we bound the expected running time of $\mathsf{Samp}(B,s)$ on every input.
By \cref{lem:leaf}, each leaf runs in expected time $\poly(|B,s|)$, and excluding recursive calls, each stage-$i$ node spends time at most $R_iN_i^{O_A(1)}(|B,s|+2)^{O(1)}$ updating widths, assembling keys of $m_i\le N_i$ entries, running $A$, checking collisions, and combining coordinates.
Because $h\ge1$ implies $N_i\le R_i\le R_im_i$ and the full tree contains at least $R_im_i$ nodes, the expected total work across the full tree (and hence also when stopping at the first success) is bounded by a fixed power of the tree size times $(|B,s|+2)^{O(1)}$.
Applying \cref{lem:size} yields the stated time bound.
\end{proof}

\subsection{Testing for a short vector}\label{sec:moment}

We certify that a lattice $L$ contains no short nonzero vector by testing whether a list of dual vectors in $L^*$, after scaling and adding continuous Gaussian noise, matches all low-degree polynomial moments of the standard normal distribution.
When $\lambda_1(L)$ is large, smoothing (\cref{lem:smooth-density}) ensures that independent draws from $D_{L^*,1}$ pass this test with high probability; when $L$ has a short vector $v$, integrality of dual inner products with $v$ creates a cosine bias that an even-degree Taylor polynomial detects on every dual list.

\begin{definition}[Moment test]\label{def:test}
Let $G$ denote the standard normal distribution on $\R^n$ with density $\phi(y)=(2\pi)^{-n/2}e^{-\|y\|^2/2}$, and write $\E_Q[p]=\E_{y\sim Q}[p(y)]$.
For a full-rank lattice $L\subset\R^n$ and an integer $1\le u\le n$, let $\Pspace$ be the space of real polynomials on $\R^n$ of total degree at most $128u$, and set
\[
 S=\dim\Pspace=\binom{n+128u}{128u},\qquad M=2^{96u+10}S,\qquad \tau=2^{-40u}.
\]
For a list $w=(w_1,\dots,w_M)$ of vectors in $\R^n$, let $Q_w$ be the distribution of $\sqrt\pi\,w_b+Z/\sqrt2$ for uniform $b\in\{1,\dots,M\}$ and independent $Z\sim G$, and define
\[
 \Delta(w)=\sup_{p\in\Pspace,\ \E_G[p^2]=1}\bigl(\E_{Q_w}[p]-\E_G[p]\bigr)^2.
\]
Given a basis of $L$ and a list $w$, the \emph{moment test} rejects if some $w_b\notin L^*$ or $\|w_b\|>16\sqrt n$; otherwise, it computes $\Delta(w)$ to additive error at most $\tau^2/4$ and accepts (passes $w$) if and only if the computed value is at most $2\tau^2$.
In particular, any valid list with $\Delta(w)\le\tau^2$ passes (since $\tau^2+\tau^2/4\le2\tau^2$), and every passing list satisfies $\Delta(w)\le2\tau^2+\tau^2/4\le4\tau^2$.
\end{definition}

Although $\Delta(w)$ is defined as a supremum over infinitely many polynomials, orthonormalizing the monomial basis under $G$ reduces $\Delta(w)$ to a finite quadratic form computable in time polynomial in $M$ and the input bit length.

\begin{lemma}[Running time]\label{lem:test-time}
Let $L$, $u$, and $M$ be as in \cref{def:test} with $M\le2^{n/4}$.
Given a rational basis $B$ of $L$ and a list $w$ of $M$ rational vectors, the moment test runs in time $M^{O(1)}$ times a polynomial in $|B,w|$.
\end{lemma}
\begin{proof}
We first verify that the dual-membership and norm checks take polynomial time.
Because $L^*=B^{-\mathsf T}\Z^n$, we check $B^{\mathsf T}w_b\in\Z^n$ and $\|w_b\|^2\le256n$ for each $1\le b\le M$ using exact rational arithmetic.

We next rewrite the supremum $\Delta(w)$ as an explicit quadratic form in a basis of $\Pspace$.
Let $f$ be the column vector listing a basis of $\Pspace$, and set $\Sigma=\E_G[ff^{\mathsf T}]$.
For every nonzero $c\in\R^S$, the nonzero polynomial $c^{\mathsf T}f$ is nonzero on a nonempty open set of positive Gaussian measure, so $c^{\mathsf T}\Sigma c=\E_G[(c^{\mathsf T}f)^2]>0$ and $\Sigma$ is positive definite.
Parameterizing $p\in\Pspace$ as $p=c^{\mathsf T}\Sigma^{-1/2}f$ gives $\E_G[p^2]=\|c\|^2$ and $\E_{Q_w}[p]-\E_G[p]=c^{\mathsf T}\Sigma^{-1/2}(\E_{Q_w}[f]-\E_G[f])$, so maximizing over unit vectors $c$ yields
\[
 \Delta(w)=\bigl(\E_{Q_w}[f]-\E_G[f]\bigr)^{\mathsf T}\Sigma^{-1}\bigl(\E_{Q_w}[f]-\E_G[f]\bigr).
\]

Choosing the monomial basis for $f$, we show that $\Sigma^{-1}$ can be computed exactly in time $M^{O(1)}$.
Each entry of $\Sigma$ and $\E_G[f]$ is a product of univariate standard normal moments; odd moments vanish and integration by parts gives $\E[Z_i^{2r}]=(2r)!/(2^r r!)$, so $\Sigma$ has integer entries of magnitude at most $(256u)!$.
By Hadamard's inequality, $\det\Sigma$ and all cofactors of $\Sigma$ have bit length $O(S(\log S+u\log(2u)))$, so $S\le M$ and $u\le\log M$ allow exact inversion of $\Sigma$ in time $M^{O(1)}$.

We next express $\Delta(w)$ as a polynomial in $\sqrt\pi$ of degree at most $256u$ with rational coefficients computable in the stated time.
For each monomial $\prod_{i=1}^n y_i^{a_i}$ of total degree $\sum_i a_i\le128u$, conditioning on $b$ and independence of the coordinates of $Z$ give
\[
 \E_{Q_w}\!\left[\prod_{i=1}^n y_i^{a_i}\right]
 =\frac1M\sum_{b=1}^M\prod_{i=1}^n
   \E_{Z_i}\!\left[\left(\sqrt\pi\,w_{b,i}+\frac{Z_i}{\sqrt2}\right)^{a_i}\right].
\]
In each binomial expansion, only even powers $Z_i^{2r}$ survive with rational value $2^{-r}\E[Z_i^{2r}]$, so multiplying the $n$ univariate factors expresses each monomial expectation as a polynomial in $\sqrt\pi$ of degree at most $128u$.
If $D$ is the product of the denominators of all entries of $w$, every coefficient has common denominator $M2^{64u}D^{128u}$ (at most $128u$ factors from $w$ and at most $64u$ factors of $1/2$ from noise variances) of bit length polynomial in $|B,w|$ and $\log M$, and the numerators are similarly bounded, so substituting into the quadratic form yields $\Delta(w)$ as a rational polynomial in $\sqrt\pi$ of degree at most $256u$.

Finally, we approximate $\sqrt\pi$ tightly enough to evaluate $\Delta(w)$ within $\tau^2/4$.
If the rational coefficients of this polynomial have absolute value at most $2^b$, then on $[1,2]$---which contains $\sqrt\pi$---its derivative has magnitude at most $(256u+1)^2 2^{b+256u}$.
Because $\tau^2/4=2^{-80u-2}$, the mean value theorem implies that evaluating the polynomial exactly at a rational approximation of $\sqrt\pi$ accurate to $b+O(u)$ bits achieves error at most $\tau^2/4$; we compute $\pi$ via the arctangent series as in \cref{lem:integer-gaussian} and extract its square root by binary search.
\end{proof}

If $L$ contains a nonzero vector of length at most $\sqrt u$, an even-degree upper Taylor polynomial of the cosine along that vector separates every dual mixture $Q_w$ from $G$, ensuring that no list can pass the moment test.

\begin{lemma}[Soundness]\label{lem:soundness}
Let $L$ and $u$ be as in \cref{def:test}.
If $\lambda_1(L)\le\sqrt u$, then no list $w$ passes the moment test for $L$.
\end{lemma}
\begin{proof}
Assume for contradiction that some list $w$ passes when $\lambda_1(L)\le\sqrt u$, so every $w_b$ lies in $L^*$ and $\Delta(w)\le4\tau^2$.
Scaling a shortest nonzero vector of $L$ by the integer $\lfloor\sqrt u/\lambda_1(L)\rfloor\ge\frac12\sqrt u/\lambda_1(L)$ (using $\lfloor x\rfloor\ge x/2$ for $x\ge1$) gives a vector $v\in L$ satisfying $u/4\le\|v\|^2\le u$.

We first lower-bound the expectation gap of $\cos(2\sqrt\pi\langle y,v\rangle)$ between $Q_w$ and $G$.
Under $y\sim G$, the inner product $2\sqrt\pi\langle y,v\rangle$ is centered normal with variance $4\pi\|v\|^2$; under $y\sim Q_w$, it equals $2\pi\langle w_b,v\rangle+\sqrt{2\pi}\langle Z,v\rangle$, where $2\pi\langle w_b,v\rangle\in2\pi\Z$ drops out of the cosine and $\sqrt{2\pi}\langle Z,v\rangle$ is centered normal with variance $2\pi\|v\|^2$.
Using $\E[\cos X]=e^{-\sigma^2/2}$ for $X\sim\mathcal N(0,\sigma^2)$ along with $u/4\le\|v\|^2\le u$ and $u\ge1$, we obtain
\begin{align*}
 \E_{Q_w}\bigl[\cos(2\sqrt\pi\langle y,v\rangle)\bigr]-\E_G\bigl[\cos(2\sqrt\pi\langle y,v\rangle)\bigr]
 &=e^{-\pi\|v\|^2}\bigl(1-e^{-\pi\|v\|^2}\bigr)\\
 &\ge(1-e^{-\pi/4})e^{-\pi u}.
\end{align*}

We next construct a polynomial $p\in\Pspace$ that upper-bounds $\cos(2\sqrt\pi\langle y,v\rangle)$ everywhere while closely approximating it in expectation under $G$.
Define
\[
 P(z)=\sum_{j=0}^{64u}\frac{(-1)^jz^{2j}}{(2j)!},
 \qquad p(y)=P(2\sqrt\pi\langle y,v\rangle)\in\Pspace.
\]
Removing the last term of $P(z)$ gives the degree-$(128u-1)$ Maclaurin polynomial of $\cos z$; because the $(128u)$th derivative of $\cos z$ is $\cos z$, Taylor's theorem gives, for some $\xi$ between $0$ and $z$,
\[
 0\le P(z)-\cos z=(1-\cos\xi)\frac{z^{128u}}{(128u)!}
 \le\frac{2z^{128u}}{(128u)!}.
\]
Under $y\sim G$, the variable $z=2\sqrt\pi\langle y,v\rangle$ has $(128u)$th moment $(128u)!(2\pi\|v\|^2)^{64u}/(64u)!$, so taking expectations under $G$ and using $\|v\|^2\le u$, $m!\ge(m/e)^m$, $2e\pi/64<1/e$, and $u\ge1$ gives
\[
 \E_G[p]-e^{-2\pi\|v\|^2}
 \le\frac{2(2\pi u)^{64u}}{(64u)!}
 \le2\left(\frac{2e\pi}{64}\right)^{64u}<e^{-10u}.
\]

Finally, we bound $\E_G[p^2]$ to apply $\Delta(w)\le4\tau^2$ and contradict the cosine lower bound.
Since $|P(z)|\le\sum_{j=0}^{64u}|z|^{2j}/(2j)!\le e^{|z|}$, we have $P(z)^2\le e^{2|z|}\le e^{2z}+e^{-2z}$, so the Gaussian moment generating function yields
\[
 \E_G[p^2]\le\E_G\bigl[e^{4\sqrt\pi\langle y,v\rangle}+e^{-4\sqrt\pi\langle y,v\rangle}\bigr]
 =2e^{8\pi\|v\|^2}\le2e^{8\pi u}.
\]
Rescaling $p$ by $(\E_G[p^2])^{1/2}$ in the definition of $\Delta(w)$ gives $|\E_{Q_w}[p]-\E_G[p]|\le\sqrt{\Delta(w)}(\E_G[p^2])^{1/2}\le2\sqrt2\,\tau e^{4\pi u}$, and combining this with $\cos(2\sqrt\pi\langle y,v\rangle)\le p(y)$ yields
\[
 \E_{Q_w}\bigl[\cos(2\sqrt\pi\langle y,v\rangle)\bigr]-\E_G\bigl[\cos(2\sqrt\pi\langle y,v\rangle)\bigr]
 \le e^{-10u}+2\sqrt2\,\tau e^{4\pi u}
 <e^{-10u}+3e^{-14u}<(1-e^{-\pi/4})e^{-\pi u},
\]
since $\tau=2^{-40u}$ and $40\ln2-4\pi>14$, a contradiction.
\end{proof}

Conversely, when $\lambda_1(L)>16\sqrt n$, smoothing makes the population noisy dual mixture pointwise close to $G$, and averaging across $M$ independent draws from $D_{L^*,1}$ concentrates all low-degree moments so that the list passes with high probability.

\begin{lemma}[Completeness]\label{lem:completeness}
Let $L$, $u$, and $M$ be as in \cref{def:test} with $M\le2^{n/4}$.
For all sufficiently large $n$,
\[
 \lambda_1(L)>16\sqrt n\quad\Longrightarrow\quad
 \Pr_{w\sim D_{L^*,1}^{\otimes M}}\bigl[w\text{ passes the moment test for }L\bigr]\ge\frac9{10}.
\]
\end{lemma}
\begin{proof}
Assuming $\lambda_1(L)>16\sqrt n$ and $w\sim D_{L^*,1}^{\otimes M}$, we first show that the population mixture $\bar Q=\E_w[Q_w]$---namely the distribution of $\sqrt\pi\,W+Z/\sqrt2$ for independent $W\sim D_{L^*,1}$ and $Z\sim G$---matches $G$ within $\tau/2$ on every normalized polynomial in $\Pspace$.
By \cref{lem:tail}, $\eta_{2^{-n}}(L^*)\le\sqrt n/\lambda_1(L)<1/16\le1/\sqrt2$, so \cref{lem:smooth-density} shows that the density $\bar q$ of $\bar Q$ satisfies $|\bar q(y)/\phi(y)-1|\le4\cdot2^{-n}$ for all $y\in\R^n$.
Because $2^{96u+10}\le M\le2^{n/4}$ implies $40u<n/4$ and hence $4\cdot2^{-n}\le2^{-40u-1}=\tau/2$, Cauchy--Schwarz gives, for every $p\in\Pspace$ with $\E_G[p^2]=1$,
\[
 \bigl|\E_{\bar Q}[p]-\E_G[p]\bigr|
 =\left|\E_G\!\left[p\left(\frac{\bar q}{\phi}-1\right)\right]\right|
 \le4\cdot2^{-n}\le\frac\tau2.
\]

We next bound the empirical deviation between $Q_w$ and $\bar Q$ uniformly over $\Pspace$ using an orthonormal basis $p_1,\dots,p_S$ of $\Pspace$ in $L^2(G)$.
Expanding $p=\sum_{r=1}^S c_rp_r$ with $\sum_{r=1}^S c_r^2=1$, splitting $\E_{Q_w}[p]-\E_G[p]$ at $\E_{\bar Q}[p]$, and applying Cauchy--Schwarz to $\sum_{r=1}^S c_r(\E_{Q_w}[p_r]-\E_{\bar Q}[p_r])$ gives
\[
 \sqrt{\Delta(w)}
 \le\left(\sum_{r=1}^S\bigl(\E_{Q_w}[p_r]-\E_{\bar Q}[p_r]\bigr)^2\right)^{1/2}+\frac\tau2.
\]
For each $r$, $\E_{Q_w}[p_r]$ is the empirical mean of the $M$ independent variables $\E_Z[p_r(\sqrt\pi\,w_b+Z/\sqrt2)]$ ($1\le b\le M$), each with expectation $\E_{\bar Q}[p_r]$ and, by Jensen's inequality and the density ratio bound, second moment at most $\E_{\bar Q}[p_r^2]\le(1+4\cdot2^{-n})\E_G[p_r^2]\le2$.
Hence each empirical mean has variance at most $2/M$, and summing over $r=1,\dots,S$ gives
\[
 \E_w\!\left[\sum_{r=1}^S\bigl(\E_{Q_w}[p_r]-\E_{\bar Q}[p_r]\bigr)^2\right]\le\frac{2S}{M}.
\]

Finally, we apply Markov's inequality and the discrete Gaussian tail bound to show that $w$ passes with probability at least $9/10$.
By Markov's inequality, the sum of squared deviations exceeds $\tau^2/4$ with probability at most $(2S/M)/(\tau^2/4)=8S/(M\tau^2)=2^{-16u-7}$, outside which $\sqrt{\Delta(w)}\le\tau/2+\tau/2=\tau$ and hence $\Delta(w)\le\tau^2$.
Every $w_b$ lies in $L^*$, and by \cref{lem:tail} and a union bound, some $w_b$ has norm exceeding $16\sqrt n$ with probability at most $Me^{-256n}\le2^{n/4}e^{-256n}$.
Thus $w$ fails to pass with total probability at most $2^{-16u-7}+2^{n/4}e^{-256n}<1/10$ for all sufficiently large $n$.
\end{proof}

\paragraph{Choosing the scale and the sample count.}
Both our decision algorithm below and the $\mathrm{coNTIME}$ verifier of \cref{thm:conp} apply the moment test to a rescaled lattice whose parameters satisfy $1\le u\le n$ and $M\le2^{n/4}$.
For a full-rank input $(B,d)$ of rank $n$, an integer $k\ge1$, and a rational $\gamma\ge1$, set
\begin{equation}\label{eq:moment-scale}
 \alpha=\frac{32\lceil\sqrt{kn}\rceil}{\gamma d},\qquad
 L=\alpha B\Z^n,\qquad u=\lceil(\alpha d)^2\rceil,\qquad
 M=2^{96u+10}\binom{n+128u}{128u}.
\end{equation}
Because $\sqrt{kn}\le\lceil\sqrt{kn}\rceil\le2\sqrt{kn}$, we have $1024kn/\gamma^2\le u\le1+4096kn/\gamma^2$, so $\gamma\ge K\sqrt k$ implies $u/n\le1/n+4096/K^2$.
Applying the standard bound $\binom{n+128u}{128u}\le[e(1+n/(128u))]^{128u}$ gives
\[
 \frac{\log M}{n}\le\frac{10}{n}+96\frac{u}{n}+
 128\frac{u}{n}\log\!\left(e\Bigl(1+\frac{n}{128u}\Bigr)\right),
\]
whose last two terms vanish as $u/n\to0$.
We may therefore fix absolute constants $K$ and $n_0$ large enough that $1/n_0+4096/K^2\le1$, $10/n_0\le1/8$, the last two terms above sum to at most $1/8$ whenever $0<u/n\le1/n_0+4096/K^2$, and \cref{lem:completeness} holds for all $n\ge n_0$, ensuring
\begin{equation}\label{eq:moment-size}
 n\ge n_0,\quad k\ge1,\quad \gamma\ge K\sqrt k
 \quad\Longrightarrow\quad 1\le u\le n,\quad M\le2^{n/4}.
\end{equation}

We also bound $\log M$ directly in terms of $n$, $k$, and $\gamma$ to control the running time of the moment test.
The same binomial bound gives $\log M=O(u\log(2+n/u))$, and substituting $u\le1+4096kn/\gamma^2$ together with $n/u\le\min\{n,\gamma^2\}$ yields
\[
 u\log(2+n/u)
 \le\log(n+2)+\frac{4096kn}{\gamma^2}\log(2+\gamma^2).
\]
Since $\log(2+\gamma^2)\le2\log(2+\gamma)$, we obtain, with an absolute implied constant,
\begin{equation}\label{eq:moment-cost}
 \log M=O\!\left(\log(n+2)+\frac{nk}{\gamma^2}\log(2+\gamma)\right).
\end{equation}

\paragraph{Deciding $\GapSVP_\gamma$.}
Drawing $M$ dual vectors via a discrete Gaussian sampler and running the moment test yields a one-sided-error decision algorithm for $\GapSVP_\gamma$, because soundness rejects every list on YES inputs even if the sampler's width guarantee fails there.

\begin{theorem}[Sampler to decision]\label{thm:moment}
Let $k\ge1$ be a fixed integer, and suppose there exist a randomized algorithm $\mathsf{Samp}$, a function $T\colon\N\to\N$ computable from $n$ in time $O(T(n))$, and a constant $c$ such that for all sufficiently large ranks $n$, given a nonsingular $B'\in\Q^{n\times n}$ and a positive rational $s$, $\mathsf{Samp}(B',s)$ outputs a point of $L=B'\Z^n$ of bit length at most $(|B',s|+2)^c$ in expected time at most $T(n)(|B',s|+2)^c$ and satisfies
\[
 s\ge16\sqrt k\,\eta_{2^{-n}}(L)\quad\Longrightarrow\quad
 \SD\bigl(\mathsf{Samp}(B',s),D_{L,s}\bigr)\le2^{-n/2}.
\]
Then for the absolute constant $K$ of~\eqref{eq:moment-size} and every fixed integer $\gamma\ge K\sqrt k$, there is a randomized algorithm with one-sided error that decides $\GapSVP_\gamma$ on inputs $(B,d)$ with nonsingular $B\in\Z^{n\times n}$, for all sufficiently large $n$, in worst-case time
\[
 T(n)\,2^{O(nk\log(2+\gamma)/\gamma^2)}(|B,d|+2)^{O(1)},
\]
with an absolute implied constant in the exponent of $2$.
\end{theorem}
\begin{proof}
We first define the core randomized procedure using the parameters of~\eqref{eq:moment-scale} and verify its soundness on YES inputs.
Given $(B,d)$ of rank $n\ge n_0$, invoke $\mathsf{Samp}$ independently $M$ times on the dual basis $\alpha^{-1}B^{-\mathsf T}$ of $L^*$ at width $s=1$, run the moment test of \cref{def:test} on the resulting list $w$ for $L=\alpha B\Z^n$, and output NO if $w$ passes and YES otherwise.
On any YES input, $\lambda_1(L)=\alpha\lambda_1(B\Z^n)\le\alpha d\le\sqrt u$, so \cref{lem:soundness} guarantees that no list passes and the procedure outputs YES with probability~$1$.

We next show that on every NO input of sufficiently large rank $n$, the procedure outputs NO with probability at least $9/10-2^{-n/4}$.
On a NO input, $\lambda_1(L)>\alpha\gamma d=32\lceil\sqrt{kn}\rceil\ge32\sqrt{kn}$, so \cref{lem:tail} gives $\eta_{2^{-n}}(L^*)\le\sqrt n/\lambda_1(L)<1/(32\sqrt k)$ and hence $1>16\sqrt k\,\eta_{2^{-n}}(L^*)$.
Each call to $\mathsf{Samp}$ therefore lies within statistical distance $2^{-n/2}$ of $D_{L^*,1}$, and~\eqref{eq:sd-product} together with $M\le2^{n/4}$ from~\eqref{eq:moment-size} gives $\SD(w,D_{L^*,1}^{\otimes M})\le M2^{-n/2}\le2^{-n/4}$.
Because $\lambda_1(L)>16\sqrt n$, \cref{lem:completeness} and~\eqref{eq:sd-map} imply that $w$ passes with probability at least $9/10-2^{-n/4}$.

Finally, we bound the expected running time and enforce a worst-case step cutoff that preserves one-sided error.
Computing $\alpha^{-1}B^{-\mathsf T}$ takes time $\poly(|B,d|)$, the $M$ calls to $\mathsf{Samp}$ take expected time at most $MT(n)(|B,d|+2)^{O(1)}$ and output at most $M(|B,d|+2)^{O(1)}$ bits, and \cref{lem:test-time} bounds the moment test, giving total expected running time at most $T(n)M^{c_1}(|B,d|+2)^{c_2}$ for explicit constants $c_1,c_2$ with $c_1$ absolute.
Because $M$ is computable from $(n,u)$ and $T(n)$ is computable in time $O(T(n))$, we can compute this bound, abort after $12\,T(n)M^{c_1}(|B,d|+2)^{c_2}$ steps, and return YES on timeout.
Returning YES on timeout preserves probability~$1$ on YES inputs, while on NO inputs Markov's inequality bounds the timeout probability by $1/12$, leaving NO probability at least $9/10-2^{-n/4}-1/12>2/3$ for large $n$; substituting~\eqref{eq:moment-cost} gives the claimed worst-case running time.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:proof-main}

We now combine our hash family $\Hfam$, the recursive sampler of \cref{thm:sampling}, and the decision reduction of \cref{thm:moment} to prove \cref{thm:main}.

\begin{proof}[Proof of \cref{thm:main}]
Assume for contradiction that $\Hfam$---which is a hash family by \cref{lem:family}(i)---fails to be infinitely-often collision resistant.
Then there exist a uniform probabilistic polynomial-time algorithm $A$ and a constant $h>0$ such that
\[
  \Pr_{K\sim U_N,\,A}\bigl[A(K)\text{ is a collision for }K\bigr]\ge N^{-h}
  \qquad\text{for all sufficiently large }N,
\]
and rounding $h$ up to an integer preserves this lower bound.

For any sufficiently large integer $\gamma$, we balance sampling and testing by setting $k=2^{\lfloor\log\gamma\rfloor}$ and instantiating \cref{thm:sampling,thm:moment}.
Since $\gamma/2<k\le\gamma$, choosing $\gamma$ sufficiently large makes $k$ large enough for \cref{thm:sampling} and ensures $\gamma\ge K\sqrt k$ once $\gamma\ge K^2$, where $K$ is the constant of \cref{thm:moment}.
For fixed $k$ and all sufficiently large $n$, we have $\log n\log\log n\le n\log(2k)/k$, so the sampler of \cref{thm:sampling} satisfies the hypothesis of \cref{thm:moment} with $T(n)=2^{\lceil c n\log(2k)/k\rceil}$ for an integer $c$ depending only on $A$ and $h$ (and since $\log(2k)$ is an integer, $T(n)$ is computable from $n$ in time $O(T(n))$).

We next bound the worst-case running time of the resulting one-sided-error algorithm for $\GapSVP_\gamma$ across all large ranks using a single constant $C$ independent of $\gamma$.
Because $\gamma/2<k\le\gamma$, the sampling and testing terms in the exponent of \cref{thm:moment} satisfy
\[
 \frac{n\log(2k)}{k}\le\frac{2n\log(2\gamma)}{\gamma}
 \le\frac{4n\log(2+\gamma)}{\gamma},
 \qquad
 \frac{nk\log(2+\gamma)}{\gamma^2}\le\frac{n\log(2+\gamma)}{\gamma}.
\]
Consequently, there is a single constant $C>0$ depending only on $A$ and $h$ (independent of $\gamma$) such that full-rank $\GapSVP_\gamma$ is decided with one-sided error in worst-case time $2^{Cn\log(2+\gamma)/\gamma}(|B,d|+2)^{O(1)}$ for every sufficiently large integer $\gamma$ and all ranks $n\ge n_0(A,h,\gamma)$.

Finally, we extend this algorithm to ranks $n<n_0(A,h,\gamma)$ via rank padding to contradict the hypothesis of \cref{thm:main}.
When $n<n_0$, pad $(B,d)$ to rank $n_0$ using \cref{lem:pad} with $\ell=\gamma d+1$ before running the algorithm above; for fixed $\gamma$, $n_0$ is a constant, so padding preserves both promises, takes polynomial time, and contributes only a constant factor $2^{Cn_0\log(2+\gamma)/\gamma}$, contradicting the assumption of \cref{thm:main} at the constant $C$.
\end{proof}

\section{Average-case hardness of NP}\label{sec:avg}

In this section, we establish our average-case hardness results for $\mathrm{NP}$.
We derive \cref{cor:heur} from the collision-resistant hash family of \cref{thm:main} via uniform-distribution search-to-decision (\cref{sec:proof-avg-i}).

\subsection{Proof of \texorpdfstring{\cref{cor:heur}}{Corollary 1.2}}\label{sec:proof-avg-i}

Because every hash function in the family of \cref{thm:main} compresses by one bit, finding collisions is a total $\mathrm{NP}$ search problem, allowing \cref{lem:uniform-search} to convert any $\HeurBPP$ decider for all of $\mathrm{NP}$ into a polynomial-time collision finder.

\begin{proof}[Proof of \cref{cor:heur}(a)]
Assume for contradiction that $(\Pi,\Unif)\in\HeurBPP$ holds for every $\Pi\in\mathrm{NP}$, and define a total NP witness relation $V$ for collisions in the hash family of \cref{thm:main}.
For a key $K\in\{0,1\}^N$ with $N\ge1$, let $V(K,w)=1$ if and only if $w=(x,y)$ consists of two distinct strings in $\{0,1\}^{\ell(N)}$ satisfying $H_K(x)=H_K(y)$; for the empty key ($N=0$), let $V$ accept only the empty witness.
By \cref{def:hash}, witnesses have bit length polynomial in $N$ and are verifiable in polynomial time, and because $H_K\colon\{0,1\}^{\ell(N)}\to\{0,1\}^{\ell(N)-1}$ compresses by one bit, the pigeonhole principle guarantees a collision for every key, so $V$ is a total NP witness relation.

Applying \cref{lem:uniform-search} to $V$ yields a single uniform probabilistic polynomial-time algorithm $S$ that contradicts \cref{thm:main}.
Specifically, for every $N\ge2$, $S(K)$ outputs a valid collision with probability at least $3/4$ over its internal coins on at least a $3/4$ fraction of keys $K\in\{0,1\}^N$, giving
\[
  \Pr_{K\sim U_N,\,S}\bigl[S(K)\text{ is a collision for }K\bigr]
  \ge\frac34\cdot\frac34=\frac9{16}>N^{-1},
\]
which contradicts \cref{thm:main} at $h=1$.

From this contradiction we deduce \cref{cor:heur}(a).
Some language $\Pi\in\mathrm{NP}$ must satisfy $(\Pi,\Unif)\notin\HeurBPP$, and hence $(\Pi,\Unif)\notin\AvgP$ by \cref{lem:avgp-heur}.
Moreover, $(\Pi,\Unif)\in\DistNP$ because the cumulative probability $\sum_{x'\preceq x}U_n(x')$ of $x\in\{0,1\}^n$ equals $(v(x)+1)/2^n$, where $v(x)$ is the integer represented by $x$ in binary, which is computable in time $\poly(n)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:heur}(b)]
We reduce collision finding for the hash family of \cref{thm:main} to $\mathrm{Collision}$ in polynomial time to place it in $\mathrm{PWPP}$.
Given a key $K\in\{0,1\}^N$ with $N\ge1$, unroll the polynomial-time evaluation algorithm for $H_K$ with $K$ hardwired into a Boolean circuit having $\ell(N)$ input bits and $\ell(N)-1$ output bits (and map the empty key to a fixed circuit of $2$ inputs and $1$ output while returning the empty witness).
This transformation runs in polynomial time and every collision of the circuit for $N\ge1$ is a collision for $K$, placing the search problem in $\mathrm{PWPP}$ by \cref{def:total}, while the upper bound on success under $U_N$ is \cref{thm:main}.
\end{proof}

\section{\texorpdfstring{$\mathrm{coNTIME}$}{coNTIME} protocols}\label{sec:conp}

We conclude by proving \cref{thm:conp}.
Setting $k=1$ in our dual-lattice moment test (\cref{def:test}) allows a deterministic verifier to certify NO instances of $\GapSVP_\gamma$ directly from a binary-encoded list of short dual vectors.

\begin{proof}[Proof of \cref{thm:conp}]
We first fix the parameters of the moment test at $k=1$ and pad small ranks so that $n\ge n_0$.
For any fixed rational $\gamma\ge K$, define $(\alpha,L,u,M)$ by~\eqref{eq:moment-scale} with $k=1$, so~\eqref{eq:moment-size} guarantees $1\le u\le n$ and $M\le2^{n/4}$ whenever $n\ge n_0$.
If $n<n_0$, first pad $(B,d)$ to rank $n_0$ using \cref{lem:pad} with $\ell=\lfloor\gamma d\rfloor+1$ (which preserves both YES and NO instances and runs in polynomial time since $n_0$ and $\gamma$ are fixed), and work with the padded rank and basis for the rest of the protocol.

We next specify the binary certificate format and the deterministic verifier.
Because $L=\alpha B\Z^n$ has dual lattice $L^*=(\alpha B)^{-\mathsf T}\Z^n$, every dual vector $w_b\in L^*$ is uniquely represented by its integer vector $z_b=(\alpha B)^{\mathsf T}w_b\in\Z^n$, and any $w_b$ meeting the norm cutoff $\|w_b\|\le16\sqrt n$ satisfies, by Cauchy--Schwarz,
\[
 |(z_b)_j|\le16\sqrt n\,\|(\alpha B)_{\cdot j}\|
 \le16n\max_{i,j}|(\alpha B)_{ij}|.
\]
We allocate a fixed-width field of polynomial length in $|B,d|$---one sign bit plus enough bits for $\lfloor16n\max_{i,j}|(\alpha B)_{ij}|\rfloor$---to each of the $Mn$ integer coordinates across $b=1,\dots,M$.
Given a certificate string, the verifier rejects if its length differs from this prescribed total bit length (reading at most one bit past that length), and otherwise decodes $z_1,\dots,z_M\in\Z^n$, reconstructs $w_b=(\alpha B)^{-\mathsf T}z_b\in L^*$ by exact rational arithmetic, and accepts if and only if $w=(w_1,\dots,w_M)$ passes the moment test of \cref{def:test} for $L$.

We now verify soundness on YES inputs and completeness on NO inputs.
On a YES input, $\lambda_1(L)=\alpha\lambda_1(B\Z^n)\le\alpha d\le\sqrt u$, so \cref{lem:soundness} ensures that no list $w$ passes the moment test and every certificate is rejected.
On a NO input, $\lambda_1(L)>\alpha\gamma d=32\lceil\sqrt n\rceil>16\sqrt n$, so \cref{lem:completeness} implies that $M$ independent draws from $D_{L^*,1}$ pass the moment test (including $\|w_b\|\le16\sqrt n$ for all $b$) with probability at least $9/10$; in particular, at least one passing list $w\in(L^*)^M$ exists, and its coordinate vectors $z_b=(\alpha B)^{\mathsf T}w_b$ fit within the prescribed field width.

Finally, we bound the deterministic running time of the verifier.
By \cref{lem:test-time}, the verifier runs in time $M^{O(1)}(|B,d|+2)^{O(1)}$ on every certificate string, and setting $k=1$ in~\eqref{eq:moment-cost} gives
\[
 \log M=O\!\left(\log(n+2)+\frac{n\log(2+\gamma)}{\gamma^2}\right).
\]
Both the $\log(n+2)$ term and any initial padding up to the absolute constant rank $n_0$ contribute only polynomial factors in $|B,d|$, giving deterministic verification time $2^{O(n\log(2+\gamma)/\gamma^2)}(|B,d|+2)^{O(1)}$ with an absolute constant in the exponent, and because $\log(2+\gamma)/\gamma^2\to0$ as $\gamma\to\infty$, choosing $\gamma$ sufficiently large achieves time $2^{\delta n}(|B,d|+2)^{O(1)}$ for any given $\delta>0$.
\end{proof}

\bibliographystyle{manuscript}
\bibliography{references}
\end{document}